\ifdefined\pdfinfoomitdate \pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid \pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo \pdfsuppressptexinfo=15\fi
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage[margin=1.05in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage{tikz}
\usetikzlibrary{svg.path}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linktoc=all,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,
 pdfstartview=Fit,bookmarksnumbered=true,bookmarksdepth=2,
 pdftitle={Optimal Mixing at the Uniqueness Threshold},
 pdfsubject={Critical mixing times for the ferromagnetic Ising, antiferromagnetic Ising and hard-core models.}}
\usepackage{fancyhdr}
\setlist[enumerate]{leftmargin=2.2em,topsep=.35em,itemsep=.25em}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\hc}{\lambda_{\mathrm c}(\Delta)}
\newcommand{\tmix}{t_{\mathrm{mix}}}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\F}{\mathcal F}
\newcommand{\Dkl}[2]{D(#1\Vert #2)}
\newcommand{\DB}{D_{\mathrm{Ber}}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\fp}{\mathbb P^{\mathrm w}}
\newcommand{\fe}{\mathbb E^{\mathrm w}}
\newcommand{\ord}{\mathbb E_{\mathrm o}}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\atanh}{atanh}
\newcommand{\tv}{\mathrm{TV}}
\newcommand{\row}{\mathcal R}
\newcommand{\trel}{t_{\mathrm{rel}}}
\newcommand{\xhigh}{x_{\scriptscriptstyle +}}
\newcommand{\xlow}{x_{\scriptscriptstyle -}}
\newcommand{\ii}{\mathrm I}
\newcommand{\hh}{\mathrm H}
\newcommand{\Ds}{D_*}
\setlist[itemize]{leftmargin=1.8em,topsep=.3em,itemsep=.2em}
\definecolor{claudecol}{HTML}{D97757}
\newcommand{\toolicon}[2]{%
  \raisebox{-.56ex}{\resizebox{!}{2.65ex}{%
    \begin{tikzpicture}[xscale=.1,yscale=-.1]
      \fill[#1] svg {#2};
    \end{tikzpicture}}}%
}
\newcommand{\openAIicon}{\toolicon{black}{M508.749 317.399C516.777 287.314 508.991 253.884 485.389 230.282C461.788 206.681 428.36 198.895 398.273 206.923C376.231 184.928 343.39 174.956 311.148 183.596C278.906 192.234 255.45 217.292 247.36 247.361C217.291 255.451 192.233 278.91 183.595 311.149C174.957 343.391 184.927 376.232 206.924 398.274C198.896 428.359 206.683 461.789 230.284 485.391C253.885 508.992 287.313 516.779 317.401 508.75C339.442 530.745 372.286 540.717 404.525 532.079C436.767 523.441 460.223 498.384 468.313 468.315C498.383 460.224 523.44 436.766 532.078 404.526C540.716 372.285 530.747 339.443 508.749 317.402V317.399ZM470.899 244.776C486.892 260.77 493.488 282.601 490.687 303.412L415.577 260.046C412.411 258.218 408.509 258.218 405.345 260.046L317.401 310.82V277.526C317.401 275.191 318.652 273.005 320.676 271.837L387.644 233.174C414.178 218.353 448.346 222.223 470.901 244.776H470.899ZM357.837 311.144L398.275 334.491V381.185L357.837 404.532L317.398 381.185V334.491L357.837 311.144ZM264.776 269.693C265.207 239.305 285.644 211.649 316.453 203.393C338.3 197.54 360.505 202.744 377.127 215.573L302.014 258.937C298.848 260.764 296.898 264.144 296.898 267.798V369.346L268.065 352.699C266.043 351.531 264.776 349.353 264.776 347.017V269.691V269.693ZM203.391 316.454C209.244 294.608 224.854 277.978 244.276 269.999V356.73C244.276 360.384 246.226 363.763 249.392 365.591L337.337 416.365L308.503 433.013C306.481 434.181 303.961 434.188 301.939 433.02L234.971 394.357C208.868 378.789 195.138 347.261 203.391 316.454ZM244.775 470.9C228.781 454.906 222.186 433.075 224.986 412.264L300.096 455.63C303.263 457.457 307.164 457.457 310.328 455.63L398.273 404.856V438.149C398.273 440.485 397.022 442.671 394.997 443.839L328.029 482.502C301.495 497.322 267.327 493.452 244.772 470.9H244.775ZM450.897 445.982C450.466 476.371 430.029 504.027 399.22 512.283C377.373 518.136 355.168 512.932 338.547 500.102L413.659 456.738C416.826 454.911 418.775 451.532 418.775 447.877V346.329L447.609 362.977C449.631 364.145 450.897 366.323 450.897 368.659V445.985V445.982ZM512.282 399.221C506.429 421.068 490.819 437.697 471.397 445.676V358.946C471.397 355.292 469.448 351.912 466.281 350.085L378.336 299.311L407.17 282.663C409.192 281.495 411.712 281.487 413.734 282.655L480.702 321.318C506.805 336.887 520.536 368.415 512.282 399.221Z}}
\newcommand{\claudeicon}{\toolicon{claudecol}{M54.375 118.75L56.125 111L58.125 101L59.75 93L61.25 83.125L62.125 79.875L62 79.625L61.375 79.75L53.875 90L42.5 105.375L33.5 114.875L31.375 115.75L27.625 113.875L28 110.375L30.125 107.375L42.5 91.5L50 81.625L54.875 76L54.75 75.25H54.5L21.5 96.75L15.625 97.5L13 95.125L13.375 91.25L14.625 90L24.5 83.125L49.125 69.375L49.5 68.125L49.125 67.5H47.875L43.75 67.25L29.75 66.875L17.625 66.375L5.75 65.75L2.75 65.125L0 61.375L0.25 59.5L2.75 57.875L6.375 58.125L14.25 58.75L26.125 59.5L34.75 60L47.5 61.375H49.5L49.75 60.5L49.125 60L48.625 59.5L36.25 51.25L23 42.5L16 37.375L12.25 34.75L10.375 32.375L9.625 27.125L13 23.375L17.625 23.75L18.75 24L23.375 27.625L33.25 35.25L46.25 44.875L48.125 46.375L49 45.875V45.5L48.125 44.125L41.125 31.375L33.625 18.375L30.25 13L29.375 9.75C29.0417 8.625 28.875 7.375 28.875 6L32.75 0.750006L34.875 0L40.125 0.750006L42.25 2.625L45.5 10L50.625 21.625L58.75 37.375L61.125 42.125L62.375 46.375L62.875 47.75H63.75V47L64.375 38L65.625 27.125L66.875 13.125L67.25 9.125L69.25 4.375L73.125 1.87501L76.125 3.25L78.625 6.875L78.25 9.125L76.875 18.75L73.875 33.875L72 44.125H73.125L74.375 42.75L79.5 36L88.125 25.25L91.875 21L96.375 16.25L99.25 14H104.625L108.5 19.875L106.75 26L101.25 33L96.625 38.875L90 47.75L86 54.875L86.375 55.375H87.25L102.125 52.125L110.25 50.75L119.75 49.125L124.125 51.125L124.625 53.125L122.875 57.375L112.625 59.875L100.625 62.25L82.75 66.5L82.5 66.625L82.75 67L90.75 67.75L94.25 68H102.75L118.5 69.125L122.625 71.875L125 75.125L124.625 77.75L118.25 80.875L109.75 78.875L89.75 74.125L83 72.5H82V73L87.75 78.625L98.125 88L111.25 100.125L111.875 103.125L110.25 105.625L108.5 105.375L97 96.625L92.5 92.75L82.5 84.375H81.875V85.25L84.125 88.625L96.375 107L97 112.625L96.125 114.375L92.875 115.5L89.5 114.875L82.25 104.875L74.875 93.5L68.875 83.375L68.25 83.875L64.625 121.625L63 123.5L59.25 125L56.125 122.625L54.375 118.75Z}}

\definecolor{leanink}{HTML}{070000}
\definecolor{leantm}{HTML}{B7B7B7}
\newcommand{\leanwordmark}{%
  \raisebox{-.46ex}{\resizebox{!}{2.48ex}{%
    \begin{tikzpicture}[xscale=.1,yscale=-.1]
      \fill[leanink] svg {M1517.43 741.036V213.551L1408.86 454.997C1408.84 455.039 1408.83 455.083 1408.81 455.125L1274.87 743.167C1273.07 747.025 1269.21 749.498 1264.96 749.509L1260.49 749.52C1256.21 749.53 1252.31 747.042 1250.51 743.153L1117.49 455.15L1003.5 211.702V738.556C1003.5 744.611 998.589 749.52 992.536 749.52H256.961C250.908 749.52 246.001 744.611 246 738.556V159.964C246 153.909 250.907 149 256.961 149C263.014 149 267.921 153.909 267.921 159.964V727.592H981.576V461.464H624.75C618.697 461.464 613.79 456.555 613.79 450.5C613.79 444.445 618.697 439.536 624.75 439.536H981.576V173.411H624.75C618.697 173.411 613.79 168.502 613.79 162.448C613.79 156.393 618.697 151.484 624.75 151.484H992.536L993.328 151.513C997.264 151.797 1000.77 154.185 1002.46 157.797L1134.38 439.536H1391.78L1518.39 157.951C1520.16 154.015 1524.07 151.484 1528.39 151.484H1530.82C1534.15 151.484 1537.29 152.993 1539.37 155.585L1985.08 710.904V159.964C1985.08 153.909 1989.99 149 1996.04 149C2002.09 149 2007 153.909 2007 159.964V739.041C2007 745.096 2002.09 750.005 1996.04 750.005H1993.6C1990.28 750.005 1987.14 748.496 1985.06 745.904L1539.35 190.581V741.036C1539.35 747.091 1534.44 752 1528.39 752C1522.33 752 1517.43 747.091 1517.43 741.036ZM1262.72 717.296L1381.68 461.464H1144.55L1262.72 717.296Z};
      \fill[leantm] svg {M2051.08 163.965V155.091H2092.89V163.965H2077.31V206H2066.67V163.965H2051.08Z};
      \fill[leantm] svg {M2099.78 155.091H2113.05L2127.07 189.295H2127.67L2141.69 155.091H2154.96V206H2144.52V172.864H2144.1L2130.92 205.751H2123.81L2110.64 172.74H2110.22V206H2099.78V155.091Z};
    \end{tikzpicture}}}%
}
\newcommand{\toolmarks}{%
  \small\sffamily
  \openAIicon\;GPT\hspace{1.65em}%
  \claudeicon\;CLAUDE%
  \hspace{1.25em}{\color{black!24}\rule[-.5ex]{.4pt}{2.5ex}}\hspace{1.25em}%
  \leanwordmark\hspace{.24em}4%
}
\fancypagestyle{opening}{%
  \fancyhf{}%
  \fancyfoot[C]{\toolmarks}%
  \fancyfoot[R]{\small\thepage}%
}
\begin{document}
\thispagestyle{opening}
\begin{center}
{\LARGE\bfseries Optimal Mixing at the Uniqueness Threshold\par}
\end{center}

\begin{abstract}
We determine the worst-case mixing time of single-site Glauber dynamics at the tree uniqueness threshold on~$n$-vertex graphs of maximum degree~$\Delta\ge3$. For zero-field Ising it is~$\Theta(n^{3/2})$ in the ferromagnetic case and~$\Theta(n^{3/2}\log(1+\rho)/\rho)$ in the antiferromagnetic case, where~$\rho=\max\{1,\sqrt n(1-n/(2\Delta))\}$. For hard-core it is~$\Theta(n^{3/2}/\sqrt{\Delta}+n\log n)$. All constants are absolute.
\end{abstract}

\tableofcontents
\clearpage

\section{Introduction}\label{sec:intro}

At the tree uniqueness threshold, all three models have worst-case mixing time of order~$n^{3/2}$ at fixed degree. The ferromagnet keeps this order at every degree. Hard-core reaches order~$n\log n$ at degree~$n/(\log n)^2$. In the antiferromagnet the order drops below~$n^{3/2}$ when~$(\Delta-n/2)/\sqrt n$ tends to infinity.

For integers~$3\le\Delta<n$, let~$\mathcal G_{n,\Delta}$ consist of the simple graphs on~$n$ vertices with maximum degree at most~$\Delta$. On~$G=(V,E)$ let~$m(x)$ count the monochromatic edges of~$x\in\{-1,1\}^V$. The zero-field Ising and hard-core laws on spins~$x$ and independent sets~$I$ are
\begin{equation*}
 \mu_{\ii}(x)\propto \beta^{m(x)},\qquad
 \mu_{\hh}(I)\propto\prod_{i\in I}\lambda_i\,.
\end{equation*}
Write~$d=\Delta-1$ and~$a=\Delta/d$. The critical parameters are
\begin{equation*}
 \beta_+=\frac{\Delta}{\Delta-2},\qquad \beta_-=\frac{\Delta-2}{\Delta},\qquad
 \hc=\frac{d^d}{(d-1)^{d+1}}\,.
\end{equation*}
Since~$2m(x)=|E|+\sum_{ij\in E}x_ix_j$, the edge weight~$\beta_\eta$ gives the Ising coupling~$\tfrac12\log\beta_\eta=\eta\vartheta$, where~$\eta=\pm1$ and~$\vartheta=\atanh(1/d)$.

Write~$X_i=x_i$ for a spin and~$X_i=\one_{\{i\in I\}}$ for an occupation indicator. Each step chooses a uniformly random vertex and resamples its coordinate conditionally on the others. With transition matrix~$P$ and stationary law~$\mu$, put
\begin{equation*}
 \tmix=\min\{k\ge0:\max_{x:\mu(x)>0}\norm{P^k(x,\cdot)-\mu}_{\tv}\le1/4\},\qquad
 \norm{\xi-\pi}_{\tv}=\tfrac12\sum_x|\xi(x)-\pi(x)|\,.
\end{equation*}
We denote the two mixing times by~$\tmix^{\ii}(G,\beta)$ and~$\tmix^{\hh}(G,\boldsymbol\lambda)$, using a scalar for a common activity.

\begin{theorem}[Critical mixing]\label{thm:main}
Put~$\rho=\max\{1,\sqrt n(1-n/(2\Delta))\}$. With absolute comparison constants,
\begin{align*}
 \max_{G\in\mathcal G_{n,\Delta}}\tmix^{\ii}(G,\beta_+)&\asymp n^{3/2}\,,\\
 \max_{G\in\mathcal G_{n,\Delta}}\tmix^{\ii}(G,\beta_-)&\asymp n^{3/2}\log(1+\rho)/\rho\,,\\
 \max_{G\in\mathcal G_{n,\Delta}}\tmix^{\hh}(G,\hc)&\asymp n^{3/2}/\sqrt{\Delta}+n\log n\,.
\end{align*}
The hard-core upper bound holds for all~$0\le\lambda_i\le\hc$. Each lower bound is attained up to an absolute factor on a graph of maximum degree exactly~$\Delta$, connected for the ferromagnet and bipartite for the other two models.
\end{theorem}

On a bipartite graph, reversing the spins on one side interchanges the two Ising chains. For~$2\Delta\le n$ there are bipartite examples with mixing time of order~$n^{3/2}$. For~$2\Delta>n$ the complete bipartite graph~$K_{\Delta,n-\Delta}$ attains the second bound. In particular, for fixed~$\varepsilon>0$ and~$\Delta\ge(1/2+\varepsilon)n$ the worst-case antiferromagnetic time is~$\Theta_\varepsilon(n\log n)$.

\subsection{A common entropy inequality}

For an input law~$\nu\ll\mu$ put~$H=\Dkl{\nu}{\mu}=\sum_{x:\nu(x)>0}\nu(x)\log(\nu(x)/\mu(x))$. Write~$-i=V\setminus\{i\}$ and set
\begin{equation*}
 A_i(\nu,\mu)=\E_\nu D\big(\nu(X_i\mid X_{-i})\Vert\mu(X_i\mid X_{-i})\big),
 \qquad \A(\nu,\mu)=\sum_i A_i(\nu,\mu)\,.
\end{equation*}
Updating site~$i$ removes exactly~$A_i$ from~$H$. We omit the arguments for the pair~$(\nu,\mu)$.

\begin{theorem}[Entropy dissipation]\label{thm:entropy}
Let~$\mu$ be any of the Gibbs laws in the upper bounds of Theorem~\ref{thm:main}. Set~$N=n$ for Ising and~$N=1+n/d$ for hard-core. For some absolute~$c>0$ and all~$\nu\ll\mu$,
\begin{equation}\label{eq:entropy}
 \A\ge cH\min\left\{1,\sqrt{\frac{1+H}{N}}\right\}\,.
\end{equation}
\end{theorem}

For~$1\le H\le N$, the time to halve~$H$ is therefore~$O(n\sqrt{N/H})$. Summing these bounds over successive halvings gives a geometric series dominated by the cost at bounded entropy. This gives a bound of order~$n\sqrt N$ in this range. For dense antiferromagnets, we improve the bound at small entropy using the upper bound~$n/2$ on the largest eigenvalue of the negative adjacency matrix. In the hard-core model the equilibrium occupation probability of each site is at most~$C/d$. Their sum replaces the number of spins in our estimate for large changes of the marginals. This helps explain the smaller value of~$N$.

\subsection{Where the leading constant comes from}

Reveal each coordinate of a sample independently with probability~$t$. At each site we also take a weak signal, a noisy spin for Ising and an occasional report of occupation for hard-core. Compare the conditional laws given the record, starting from~$\nu$ and~$\mu$, and let~$F(t)$ be their expected relative entropy with records sampled under~$\nu$. For small~$t$ we prove
\begin{equation*}
 -tF'(t)\le\left(1+\frac{C}{\log^2(e/t)}\right)F(t)\,.
\end{equation*}
Integration gives~$sF(s)\le C\A$ once we bound~$F$ at a fixed positive time by~$C\A$. We choose~$s$ of order~$\min\{1,\sqrt{(1+H)/N}\}$ so that~$F(s)\ge H/2$. A fixed positive excess in the coefficient of~$F(t)$ would change the power of~$s$ and hence the mixing exponent in the upper bound.

Why should the coefficient be one? The derivative of~$F$ is governed by one-site marginal divergences. We bound their sum using the influence of a site on the other sites. On the~$\Delta$-regular tree a forward vertex has~$d$ children. At the critical fixed point of either recursion each child contributes an absolute derivative~$1/d$. At the root there can be~$\Delta$ children. A simple path of length~$j$ from an unrevealed root avoids the full observations with probability~$(1-t)^j$. Summing this estimate with the first factor~$a=\Delta/d$ gives the leading term~$a/t$. We need~$1/t$.

The additional loss comes from observations off the path. In both models we give each step a weight symmetric in the two endpoint messages. A single recursion then computes the loss along the route to one observed site. Testing all descendants at a suitable depth gives a first-order loss of~$at$ per step, cancelling the root factor. For hard-core the loss depends on the observed value, whose law may be far from equilibrium.

We observe the same sample in two rounds. Given the pooled record, the labels of the rounds are still random, while the final conditional laws are fixed. This lets us bound the entropy cost of sites where the influence estimate fails even when the input is arbitrarily close to equilibrium.

Section~\ref{sec:entropy} proves the reduction to estimates on~$F$. Section~\ref{sec:ising} puts both recursions in the same coordinates. Section~\ref{sec:paths} estimates influence by a walk on the recursion tree. Sections~\ref{sec:comparison} and~\ref{sec:rows} prove the entropy bounds, with the block tests in Appendix~\ref{sec:tests}. Section~\ref{sec:dense-upper} gives the refinement for dense antiferromagnets. Section~\ref{sec:lower} gives the lower bounds independently of the entropy argument.

\subsection{Prior work}

Chen, Chen, Yin and Zhang~\cite[Theorems~1.1 and~1.2]{CCYZ} proved polynomial mixing at the tree uniqueness threshold for hard-core and for both signs of the Ising interaction. For each sign and each fixed degree they obtained a lower bound of order~$n^{3/2}$ on an infinite family. For the ferromagnet, Prodromidis and Sly~\cite[Theorem~1.1]{PS24} obtained a polynomial upper bound on regular graphs. On random regular graphs of fixed degree, their magnetization estimate gives an~$\Omega_\Delta(n^{3/2})$ lower bound with high probability~\cite[Corollary~1.3 and its proof]{PS26}. Their continuous-time generator is~$n(P-I)$, so their~$O_\Delta(n^{-1/2})$ upper bound on the spectral gap gives this lower bound in updates.

For connected regular graphs of fixed degree, Bencs et al.~\cite[Theorem~10]{Bencs} bounded the total ferromagnetic Ising influence at criticality by~$O_\Delta(\sqrt n\log n)$ using the self-intersection time of a nonbacktracking walk. For the ferromagnet, Pei~\cite[Theorem~1.1 and Corollary~1.3]{Pei} proved an~$O(\sqrt n)$ influence row bound uniform over degrees, fields and pinnings, and an~$O(n^{2+2/(\Delta-2)}\log(en))$ mixing bound in zero field.

For hard-core, Chen and Jiang~\cite[Theorem~1.1]{CJ} improved the polynomial upper bound. Chen, Ju, Miao, Yin and Zhang~\cite[Condition~1 and Theorem~1.3]{CJMYZ} treated more general antiferromagnetic two-spin systems. For the common critical activity and actual maximum degree~$\Delta$, Ju, Liu and Yin~\cite[Theorems~1.10 and~2.4]{JLY} obtained spectral independence of order at most~$\sqrt{n/\Delta}$ and a mixing bound of
\begin{equation*}
 O\!\left(n(n/\Delta)^{1+1/(\Delta-2)}\log^2 n\right)
\end{equation*}
with an absolute constant, taking relative excess zero and accuracy~$1/8$. Their Corollary~6.16 gives a lower bound~$\Omega_\Delta(n^{3/2})$ at every fixed degree. Theorem~\ref{thm:main} answers the question about the optimal order at fixed degree in their Section~9 and gives the dependence on~$\Delta$.

Our upper bounds use ideas from spectral independence~\cite[Definition~1.2]{ALO}, entropic independence~\cite[Proposition~39]{AJK} and localization~\cite{CE}. The hard-core recursion uses ordered deletions~\cite{W} and the potential in~\cite{LLY,SSSY}. The comparison of squared errors with a uniform walk that keeps track of earlier deletions also occurs in Ke Shi's \href{https://github.com/KeShih/critical-counting/blob/main/paper/hard-core.pdf}{hard-core counting argument} (Section~2, (2.4)--(2.7)).

Throughout, logarithms are natural. The letters~$c,C$ denote positive absolute constants that may vary between occurrences unless a dependence is indicated.

\section{From observations to mixing}\label{sec:entropy}

Theorem~\ref{thm:entropy} gives the hard-core upper bound and an~$O(n^{3/2})$ bound for both Ising models. Section~\ref{sec:dense-upper} sharpens the latter for dense antiferromagnets. We first derive these bounds and then reduce Theorem~\ref{thm:entropy} to three bounds on the expected remaining entropy.

\subsection{Dissipation along the chain}

For any joint laws~$\xi\ll\pi$ on a finite space, splitting the log likelihood ratio into two terms gives the chain rule
\begin{equation}\label{eq:chain}
 \Dkl{\xi}{\pi}=\Dkl{\xi_U}{\pi_U}
  +\E_{u\sim\xi_U} \Dkl{\xi(W\mid U=u)}{\pi(W\mid U=u)}
\end{equation}
for a pair~$(U,W)$. In particular a common channel cannot increase divergence. We use two other consequences. Applying this to an event attaining total variation gives~$2\norm{\xi-\pi}_{\tv}^2\le\Dkl{\xi}{\pi}$, since the Bernoulli divergence~$\DB(q\Vert p)$ has second derivative~$1/[q(1-q)]\ge4$ in~$q$. Comparing~$\xi$ to the probability law proportional to~$e^f\pi$ gives
\begin{equation}\label{eq:variational}
 \Dkl{\xi}{\pi}\ge\E_\xi f-\log\E_\pi e^f\,.
\end{equation}

\begin{proof}[Mixing bounds from Theorem~\ref{thm:entropy}]
Let~$Q_i$ be the update at~$i$. By~\eqref{eq:chain}, $\Dkl{\nu Q_i}{\mu}=H-A_i$. Convexity in the input law and~$P=n^{-1}\sum_i Q_i$ imply
\begin{equation}\label{eq:step}
 \Dkl{\nu P}{\mu}\le H-\A/n\,.
\end{equation}
We first show that the iteration may start with entropy~$O(n)$. In the Ising model this holds from every state since~$\Delta\vartheta\le(3/2)\log3$, by monotonicity of~$\atanh(x)/x$. In the hard-core model positive activities can be arbitrarily small. Run~$\lceil4n\log(en)\rceil$ updates. With probability at least~$1-n(en)^{-4}>15/16$ every vertex has been chosen. Given a sequence of choices visiting all vertices, the last update of~$i$ leaves it occupied with probability at most~$\lambda_i/(1+\lambda_i)$. Sites with zero activity always stay vacant. Since~$\hc\le4$, the resulting law~$\nu$ satisfies
\begin{equation*}
 \Dkl{\nu}{\mu}\le \sum_i\log(1+\lambda_i)+
       \sum_{0<\lambda_i<1}\lambda_i\log(1/\lambda_i)\le Cn\,.
\end{equation*}
This also holds for the mixture over all successful sequences.

Write~$H_k=\Dkl{\nu P^k}{\mu}$ after this initialization. By~\eqref{eq:entropy} and~\eqref{eq:step},
\begin{equation*}
 H_k-H_{k+1}\ge(c/n)B(H_k),\qquad B(x)=x\min\{1,\sqrt{(1+x)/N}\}\,.
\end{equation*}
Since~$B$ is increasing, each step ending above~$1/32$ uses at least~$c/n$ of the integral
\begin{equation*}
 \int_{1/32}^{Cn}\frac{dx}{B(x)}
 \le\int_{1/32}^{Cn}\left(\frac1x+\frac{\sqrt N}{x^{3/2}}\right)dx
 =O(\log n+\sqrt N)\,.
\end{equation*}
At entropy at most~$1/32$ the distance is at most~$1/8$, leaving room for the probability of missing a site. Now use~$\log n=O(\sqrt n)$ for Ising and~$N\asymp n/\Delta$ for hard-core.
\end{proof}

\subsection{Observing a configuration}\label{sec:channels}

Reveal information about a single sample~$X$, using the same channel for both laws and averaging the record under~$\nu$. Independently at each site, reveal~$X_i$ with probability~$t$. Write~$S$ for the set revealed. We add a weaker signal at every site to ensure some contraction even in regions missed by~$S$. For~$0<t\le1$ set
\begin{equation}\label{eq:parameters}
 L_t=\log(e/t),\qquad \delta=L_t^{-2},\qquad r=t\delta\,,
\end{equation}
with~$r(0)=0$. Given~$X$, draw the signals independently of one another and of~$S$, including at sites whose values are already known.
\begin{itemize}
 \item For Ising observe a sign~$\sigma_i$ with probability~$e^{\sqrt r \sigma_i X_i}/(2\cosh\sqrt r)$. The reference law acquires the field~$\sqrt r \sigma_i$ at each site, with spins in~$S$ pinned.
 \item For hard-core report each occupied site with probability~$1-e^{-r}$. Delete~$S$, the reported sites, neighbors of known occupied sites and sites of zero activity. The remaining activities are~$\lambda_i e^{-r}$ since a missing report has likelihood~$e^{-rX_i}$.
\end{itemize}
Full observations and occupation reports are the coordinate and negative-field localizations of Chen and Eldan~\cite[Sections~2.1.1 and~2.4.4]{CE}. Independent reveal times also appear in Ju, Liu and Yin~\cite[Section~5.3]{JLY}.

Let~$Y=(S,X_S,\mathcal J)$, where~$\mathcal J$ denotes the signs or the set of reports. Write~$\xi=\nu(\cdot\mid Y)$, $\pi=\mu(\cdot\mid Y)$ and~$\F$ for the free sites of~$\pi$.
For a binary coordinate let~$p_i$ and~$q_i$ be its probabilities of the larger value under~$\pi$ and~$\xi$. Set~$z_i=q_i-p_i$, $v_i=p_i(1-p_i)$ and~$D_i=\DB(q_i\Vert p_i)$. At fixed sites~$z_i=D_i=0$. The expected remaining entropy is
\begin{equation*}
 F(t)=\E_Y D_Y,\qquad D_Y=\Dkl{\xi}{\pi},\qquad F(0)=H\,.
\end{equation*}
By~\eqref{eq:chain}, $F(t)=H-\Dkl{\nu_Y}{\mu_Y}$. In particular~$F$ is continuous at zero, since~$\nu_Y(y)/\mu_Y(y)$ is bounded by~$\max_{x:\mu(x)>0}\nu(x)/\mu(x)$ on the support of~$\mu_Y$. We use~$0\log0=0$.

\begin{lemma}[Cost of observations]\label{lem:chain}
Vary the reveal probability~$t$ and the signal parameter~$r$ independently, writing~$F(t,r)$ for the expected remaining entropy. For~$0<t<1$ and~$0<r\le64$,
\begin{equation}\label{eq:derivative}
 -(1-t)\partial_t F(t,r)=\E_Y\sum_i D_i,\qquad
 0\le-\partial_r F(t,r)\le C\E_Y\sum_i D_i\,.
\end{equation}
For any common channel, $\E_Y A_i(\xi,\pi)\le A_i$.
\end{lemma}
\begin{proof}
Vary one site at a time. By~\eqref{eq:chain} the entropy lost to any further observation equals the divergence of its two predictive laws, averaged over the old data. For a reveal or report we can forget its exact time, whose conditional law given the enlarged record is independent of~$X$. An unrevealed site has reveal rate~$1/(1-t)$. Over an increment~$du$ in~$r$ an unreported hard-core site reports with probabilities~$q_i(1-e^{-du})$ and~$p_i(1-e^{-du})$. The derivative of their divergence at zero is~$q_i\log(q_i/p_i)-q_i+p_i\le D_i$ by nonnegativity of the complementary term. Fixed sites cost zero.

For Ising, condition on every observation except~$\sigma_i$. If~$u,v$ are the resulting input and reference spin means and~$a_0=\tanh\sqrt r$, the divergence of the two laws of~$\sigma_i$ is
\begin{equation*}
 \DB\left(\tfrac{1+a_0 u}2\Big\Vert\tfrac{1+a_0 v}2\right)
 =\int_v^u\frac{a_0^2(u-y)}{1-a_0^2y^2}\,dy\,.
\end{equation*}
Since~$0\le (a_0^2)'\le1$ and~$a_0\le\tanh8<1$, its derivative lies between zero and~$C(u-v)^2$. Observing the sign sends both means through~$y\mapsto(y+\sigma_i a_0)/(1+\sigma_i a_0 y)$, whose derivative is bounded below by an absolute positive constant. Hence~$(u-v)^2\le C D_i$ for either outcome. Sum the partial derivatives.

Finally expand the divergence of~$(X_i,Y)$ given~$X_{-i}$ in both orders. This gives
\begin{equation}\label{eq:costdrop}
 \E_Y A_i(\xi,\pi)=A_i-\E_\nu\Dkl{\nu(Y\mid X_{-i})}{\mu(Y\mid X_{-i})}\le A_i\,.
\end{equation}
For a fixed set~$S$ of full observations alone,
\begin{equation}\label{eq:costpin}
 \E_{X_S\mid S} A_i(\xi,\pi)=\one_{\{i\notin S\}}A_i\,.
\end{equation}
\end{proof}

Returning to~$F(t)=F(t,t\delta)$, we have~$(t\delta)'=\delta+2L_t^{-3}$. Thus Lemma~\ref{lem:chain} gives for small~$t$
\begin{equation}\label{eq:ratecost}
 -F'(t)\le(1+C\delta)\E_Y\sum_i D_i\,.
\end{equation}

\subsection{The coefficient of the entropy loss}

\begin{proposition}\label{prop:rates}
There are absolute constants~$T\in(0,1/4)$ and~$C>0$ such that for each model in Theorem~\ref{thm:entropy} and~$0<t\le T$,
\begin{align}
 -F'(t)&\le C\min\big\{\sqrt N F(t),\, F(t)+\sqrt{NF(t)}\big\}\,,\label{eq:first}\\
 -F'(t)&\le \frac{1+C\delta}{t}F(t)\,,\label{eq:sharp}\\
 F(T)&\le C\A\,.\label{eq:last}
\end{align}
\end{proposition}
Sections~\ref{sec:ising} and~\ref{sec:paths} develop the recursions and influence bounds. Section~\ref{sec:comparison} uses these to prove~\eqref{eq:first} and~\eqref{eq:last}. Section~\ref{sec:rows} proves~\eqref{eq:sharp} for both models, using the tests in Appendix~\ref{sec:tests}.

\begin{proof}[Proof of Theorem~\ref{thm:entropy} from Proposition~\ref{prop:rates}]
For~$H>0$, put~$s=c_0\min\{1,\sqrt{(1+H)/N}\}$ with~$c_0<T$ small. Since~$F\le H$, \eqref{eq:first} gives
\begin{equation*}
 H-F(s)\le CsH\min\{\sqrt N,1+\sqrt{N/H}\}
 \le CsH\left(1+\sqrt{2N/(1+H)}\right)\le H/2\,.
\end{equation*}
For~$g(t)=t\exp(C/L_t)\asymp t$ we have~$g'/g=(1+C\delta)/t$. Thus~\eqref{eq:sharp} gives~$(gF)'\ge0$. Integrating and using~\eqref{eq:last} yields
\begin{equation}\label{eq:interpolate}
 sH/2\le sF(s)\le g(T)F(T)\le C\A\,.
\end{equation}
This proves~\eqref{eq:entropy}. For~$H=0$ it holds directly.
\end{proof}

The coefficient one in~\eqref{eq:sharp} is decisive. Replacing it by~$1+\eta$ for a fixed~$\eta>0$ would give a factor~$s^{1+\eta}$ in~\eqref{eq:interpolate}, losing a power of~$N$ at bounded positive entropy.

\section{The two recursions}\label{sec:ising}

Call a marginal computation a \emph{query}. It has one child query for each remaining neighbor. The root has~$\Delta$ slots. At each subsequent \emph{forward} query omit the incoming edge, leaving~$d$ slots. Dummies and deleted neighbors are missing slots. Both recursions delete the current vertex, so the labels on a branch form a simple path.

In both models let~$U=\tfrac12\log(p/(1-p))$ be the half-log-odds. Write~$b=1/d$. The absolute derivative of~$U$ in a child's half-log-odds~$U_i$ will be a function~$\omega_i=\omega(U_i)$ of that child alone. Choose a message~$u$ so that
\begin{equation}\label{eq:symmetric}
 \frac{du}{dU}=x=\sqrt{d\,\omega(U)},\qquad
 K_i:=\left|\frac{\partial u}{\partial u_i}\right|
 =\frac{x\omega_i}{x_i}=\frac{x x_i}{d}\,.
\end{equation}
This makes the derivative symmetric and equal to~$1/d$ at the critical fixed point~$x=x_i=1$. Use~$x_i=K_i=0$ for missing children.

\subsection{Ising spins}

Recall the coupling~$\eta\vartheta$ with~$\vartheta=\atanh b$ and~$\eta=\pm1$. In a graph~$J$ with field~$g$, so the weight has the extra factor~$e^{g\cdot X}$, write~$U_i(J,g)=\atanh(\E X_i)$ for the half-log-odds at~$i$. Order its neighbors as~$j_1,\ldots,j_k$. Fixing~$X_i$ to either sign gives
\begin{equation*}
 e^{2U_i(J,g)}=e^{2g_i}\frac{Z_{J-i}(g+\eta\vartheta\sum_l e_{j_l})}{Z_{J-i}(g-\eta\vartheta\sum_l e_{j_l})}\,,
\end{equation*}
where~$Z$ denotes the partition function and~$e_v$ the coordinate vector at~$v$. Change each neighbor's shift from~$-\eta\vartheta$ to~$\eta\vartheta$ in order. At step~$l$ take~$g^{(l)}$ with shifts~$\eta\vartheta$ on earlier neighbors, $-\eta\vartheta$ on later neighbors and zero at~$j_l$. With~$M_l$ the mean there, the ratio for this step is~$(1+\eta bM_l)/(1-\eta bM_l)$. Thus
\begin{equation}\label{eq:isingrec}
 U_i(J,g)=g_i+\eta\sum_{l=1}^k f\big(U_{j_l}(J-i,g^{(l)})\big),
 \qquad f(v)=\atanh(b\tanh v)\,.
\end{equation}

A pinned neighbor contributes a field of magnitude~$\vartheta$, as does a neighbor deleted earlier by~\eqref{eq:isingrec}, except that the predecessor contributes zero. Thus at a forward query with~$k$ live children, field~$g$ before these shifts and half-log-odds~$U$,
\begin{equation}\label{eq:ishift}
 U=g+\sigma+\eta\sum_i f(U_i),\qquad |\sigma|\le(d-k)\vartheta\,.
\end{equation}
By~\eqref{eq:isingrec} the choice in~\eqref{eq:symmetric} gives
\begin{equation}\label{eq:ipath}
 \omega(U)=f'(U),\qquad x=\sqrt{\frac{1-\tanh^2 U}{1-b^2\tanh^2 U}},\qquad
 u(U)=\int_0^U x(v)\,dv\,.
\end{equation}
Since~$x\le C/\cosh U$, the message is bounded, including its limits at pins. Also~$|dx/du|=|(\log x)'(U)|\le1$.

\paragraph{Contraction from a sign.}
For~$0<r\le64$ put~$r_*=\min(r,1)$. Under the noisy signs and any additional spin field of size at most~$r_*/2$, every forward query satisfies
\begin{equation}\label{eq:islack}
 1-d\sum_i K_i^2=1-x^2\,\frac1d\sum_i x_i^2
 \ge c\big((x-1)^2+r_*\big)\,.
\end{equation}
Indeed the left side controls both~$1-x^2$ and the average of~$1-x_i^2$. These losses control~$\tanh^2 U$, the fraction of missing slots and the average of~$\tanh^2 U_i$ over all slots, counting missing inputs as zero. Since~$|U|\le C$, $|f(v)|\le Cb|\tanh v|$ and~$d\vartheta\le C$, squaring~\eqref{eq:ishift} and using Cauchy--Schwarz shows that they also control~$g^2\ge r_*/4$.

For~$0\le r\le64$ both probabilities of every free spin before tilting are bounded below by an absolute constant, even given all other spins, since the absolute field is at most~$8+\Delta\vartheta$.

\subsection{Hard-core occupations}

We use the vacancy recursion of Weitz~\cite[proof of Theorem~3.1]{W}. A query~$Q$ asks for the occupation probability~$p$ at a vertex of an induced subgraph. Order its neighbors. The query for child~$i$ deletes the current vertex and the preceding neighbors. With child probabilities~$p_i$ in these smaller graphs, at local activity~$\ell$,
\begin{equation}\label{eq:odds}
 \frac p{1-p}=\ell\prod_i(1-p_i)\,.
\end{equation}
Indeed the ratio is~$\ell$ times the probability that the neighbors are vacant given vacancy of the current vertex. Test this event in order and set~$p_i=0$ for missing children. Since~$dp/dU=2p(1-p)$, taking half the logarithm in~\eqref{eq:odds} gives
\begin{equation}\label{eq:message}
 \omega(U)=p,\qquad x=\sqrt{dp},\qquad u=\sqrt d\,\atanh\sqrt p\,.
\end{equation}
In odds coordinates the unscaled potential is~$\operatorname{arsinh}\sqrt{p/(1-p)}$, the message of Sinclair, Srivastava, \v{S}tefankovi\v{c} and Yin~\cite[eq.~(10)]{SSSY}. Its derivative is half the potential of Li, Lu and Yin~\cite[Section~3]{LLY} at the hard-core parameters. For activities at most~$e\hc$, both~$x$ and~$u$ are bounded by absolute constants since~$d\hc=(1-1/d)^{-d-1}\le8$. For the numerical bound, $d=2$ gives equality and for~$d\ge3$ use~$(1+1/(d-1))^{d+1}\le e(3/2)^2$. At any free vertex we have
\begin{equation}\label{eq:comparable}
 p\asymp \ell,\qquad 1-p\ge c,\qquad p\le C/d\,.
\end{equation}
For the lower bound in the first comparison, use~$(1+e\hc)^{-\Delta}$ as a lower bound for the vacancy product in~\eqref{eq:odds}.

At~$\ell=\hc$ with all~$d$ forward inputs equal to~$1/d$, the recursion gives~$p=1/d$ and~$K_i=1/d$. The next estimate quantifies the loss away from this equality case.

\begin{lemma}[Squared contraction and its deficit]\label{lem:slack}
At a forward query with~$0\le\ell\le\hc$ and inputs in~$[0,e\hc/(1+e\hc)]$, for some absolute~$c>0$,
\begin{equation}\label{eq:slack}
 1-\left(\sum_i K_i\right)^2\ge L_2:=1-d\sum_i K_i^2
 \ge c\big((dp-1)^2+1-\ell/\hc\big)\,.
\end{equation}
In particular, for real~$b_i$,
\begin{equation}\label{eq:square}
 \left(\sum_i K_i b_i\right)^2\le \frac1d\sum_i b_i^2\,.
\end{equation}
\end{lemma}
\begin{proof}
Put~$s=\sum_i p_i$ and~$D_d(s)=(1-s/d)^{-d}$. By AM--GM in~\eqref{eq:odds}, $pD_d(s)\le\ell(1-p)$. The tangent of~$D_d$ at one is~$\hc(ds-1)$ and~$D_d''\ge1$, so
\begin{equation*}
 L_2=1-dps\ge(1-p)(1-\ell/\hc)+\frac{p(s-1)^2}{2\hc}\,.
\end{equation*}
Since~$dp,d\hc\le8$, this controls~$(dp-1)^2=(dp(1-s)-L_2)^2$. Both remaining inequalities follow by Cauchy--Schwarz.
\end{proof}

\subsection{Boundary and field changes}

The same cubic contraction controls the response in both models. For related estimates see Pei~\cite[Lemma~2.1 and Proposition~2.2]{Pei} for uniform positive Ising fields and Ju, Liu and Yin~\cite[Lemma~2.2]{JLY} for common critical hard-core activity. Use spin fields for Ising and log activities for hard-core.

\begin{lemma}\label{lem:cont}
Allow arbitrary Ising fields, hard-core activities at most~$\hc$ and any pinning.
\begin{enumerate}[label=(\roman*)]
 \item Compare two forward trees to depth~$k$, allowing field changes of size~$\gamma\le1$. Stop at a mismatch of slots or an exceptional input. At stops and at depth~$k$ allow arbitrary Ising messages including pins, or hard-core inputs in the range of Lemma~\ref{lem:slack}. If a uniform choice among~$d$ slots at each step encounters an early stop with probability~$\epsilon$, then
 \begin{equation}\label{eq:prune}
 |x-x'|\le |u-u'|\le C\big((k+1)^{-1/2}+\gamma^{1/3}+\sqrt\epsilon\big)\,.
 \end{equation}
 \item A field tilt of size~$\gamma\le1$ changes the log odds at any free site by at most~$C\gamma^{1/3}$, hence its probability by at most~$C\gamma^{1/3}$ in relative terms.
\end{enumerate}
\end{lemma}
\begin{proof}
For this comparison fill missing slots with constant inputs. Use vacancy for hard-core and a pin or zero message for an Ising shift of~$\pm\vartheta$ or zero. Put~$u_*=0$ for Ising and~$u_*=\sqrt d\,\atanh(1/\sqrt d)$ for hard-core. At the original field and all allowed inputs,
\begin{equation}\label{eq:cubic}
 d\sum_i K_i^2\le1-c(u-u_*)^2,\qquad |dx/du|\le1\,.
\end{equation}
In Ising use~$d\sum K_i^2\le x^2$ and~$|u|\le C|\tanh U|$. In hard-core use~\eqref{eq:slack} and~\eqref{eq:message}, since~$du/dx=1/(1-p)\le C$ gives~$|u-u_*|\le C|dp-1|$.

Let~$s=|u-u'|$ and~$s_i$ be the corresponding child errors. Interpolate the inputs linearly, then change the field. By Cauchy--Schwarz in~\eqref{eq:cubic}, the speed of~$u+c_0(u-u_*)^3$ is at most~$(d^{-1}\sum_i s_i^2)^{1/2}$ on the first segment for small~$c_0$. Its field derivative is bounded since that of~$u$ is~$x$ or~$x/2$. Since~$|v^3-w^3|\ge|v-w|^3/4$,
\begin{equation*}
 s+c_0s^3/4\le\left(d^{-1}\sum_i s_i^2\right)^{1/2}+C\gamma\,.
\end{equation*}
Put~$B_k=A((k+1)^{-1/2}+\gamma^{1/3})$. For large absolute~$A$ we have~$B_k+c_0B_k^3/4\ge B_{k-1}+C\gamma$ for~$k\ge1$. Induct on~$k$ to get~$s\le B_k+A\sqrt\epsilon$. This holds at stops and at depth zero by boundedness. Otherwise the root mean square of the child errors is at most~$B_{k-1}+A\sqrt\epsilon$ by the triangle inequality, since the child stop probabilities average to~$\epsilon$.

For a pure tilt let~$k\to\infty$ on the finite tree with identical terminal slots and no early stops. At a full root the log odds have absolute derivatives~$2x_i/d$ in the child messages and at most two in the field. This proves~(ii), since the log probability is 1-Lipschitz in the log odds. The same root bound gives~$O(1/\sqrt k)$ for a change at depth~$k\ge1$ alone.
\end{proof}

\section{Influence on the recursion tree}\label{sec:paths}

For a field~$h$ let~$\pi_h\propto e^{h\cdot X}\pi$. For a free site~$i$ define its absolute influence row sum, including the diagonal, by
\begin{equation}\label{eq:defrow}
 \row_i(\pi)=\sum_{j\in\F}\frac{|\Cov_\pi(X_i,X_j)|}{\Var_\pi X_i}\,.
\end{equation}
The ratio without the absolute value is the slope in the regression of~$X_j$ on the binary variable~$X_i$. We will bound the sum by following one random path, even when a site occurs many times in the tree.

\subsection{A walk on the recursion tree}

Use fixed orders or independent uniform permutations, always restricting an order of all original neighbors to the remaining ones. A query includes the prefix of choices and orders leading to it, before drawing its own order. Its exact marginal is independent of this next order. Write~$\ord$ for order averaging.

Call the tree before observations the \emph{static tree}. Intersecting the graph at each query with~$\F$ commutes with the deletions. For Ising keep the shifts from earlier deletions along a live prefix and add the fields from pinned neighbors. Even if the prefix is cut, we can test its static query separately. In that case keep earlier deletion shifts on neighbors already absent and apply pins only to vertices still present, so~\eqref{eq:ishift} still holds.

A \emph{uniform walk} chooses among all~$d$ slots at each forward query, or~$\Delta$ slots at a full root, independently of the orders. Write~$\fe_Q,\fp_Q$ for the joint law from~$Q$ and~$Q^{(j)},x_j$ for the query and its value of~$x$ after~$j$ steps. A missing slot kills the walk. All subsequent weights are zero.

\paragraph{Derivative mass.}
A forward step multiplies the weight by~$x_j x_{j+1}=dK_i$ when it chooses child~$i$. The expected product in~$k$ steps from a forward query is the \emph{derivative mass}
\begin{equation*}
 Z_k(Q)=\fe_Q\prod_{j=0}^{k-1}x_j x_{j+1},\qquad
 Z_{k+1}(Q)=\ord\sum_i K_i Z_k(Q_i)\,.
\end{equation*}
Set~$Z_0=1$ at live queries and~$Z_k=0$ on death. Given the walk up to a forward query, the multiplier has second moment~$\ord\,d\sum_i K_i^2$. When this is at most one at every forward query, the masses decrease in~$k$, and iterating Cauchy--Schwarz gives
\begin{equation}\label{eq:walk}
 Z_{j+k}(Q)^2\le\fe_Q Z_k(Q^{(j)})^2\le\fp_Q(\text{survival to }j)\,.
\end{equation}
In particular~$1-Z_{h-j}(Q^{(j)})^2$ is a supermartingale as we expose steps and their departure orders up to time~$h$. Any reward at a stopping time bounded by this loss has expectation at most~$1-Z_h(Q)^2$.

\paragraph{Influence sums.}
Differentiating~$U_v$ at a free root~$v$ in the field at~$w$ and dividing by the local derivative at~$v$ gives~$\Cov(X_v,X_w)/\Var(X_v)$. The local derivative is one in Ising and~$1/2$ in hard-core. It cancels throughout the tree, leaving a factor~$\omega_i=x_i^2/d$ in absolute value at each step to a child~$i$.

For the walk from~$v$ and~$l\ge1$ put
\begin{equation}\label{eq:phi}
 M_1=a x_1,\qquad M_{l+1}=M_l x_l x_{l+1},\qquad
 R_l=\fe_v M_l,\qquad S_l=\fe_v[M_l x_l]\,.
\end{equation}
Here~$M_l x_l=a\prod_{j=1}^l x_j^2$ and each path of length~$l$ has probability~$1/(a d^l)$ for fixed orders. Summing absolute derivatives over occurrences therefore bounds~\eqref{eq:defrow} by
\begin{equation}\label{eq:row}
 \row_v(\pi)\le1+\sum_{l\ge1}S_l,\qquad
 S_l\le C R_l,\qquad R_{l+j}\le R_l\sup_Q Z_j(Q)\,.
\end{equation}
The supremum is over forward queries, since the expected remaining multiplier after~$l$ steps is~$Z_j(Q^{(l)})$. Also~$R_1\le C$.

\subsection{How much weight can reach one vertex?}\label{sec:walks}

We assign weight~$d^{-j}$ to a simple path of length~$j$. Each level carries bounded total weight, but we also need to know how much can accumulate at a specified vertex over many levels. For hard-core we will test neighbors of a path. There the extra factor~$1/d$ for induced paths pays for the choice of a neighbor.

\begin{lemma}\label{lem:pair}
On any finite simple graph with maximum degree at most~$\Delta=d+1\ge3$, for vertices~$x,z$ and simple paths~$\gamma:x\to z$ of positive length, there is an absolute~$C$ such that
\begin{equation}\label{eq:pair}
 \sum_{\gamma:x\to z}|\gamma|d^{-|\gamma|}\le C,\qquad
 \sum_{\substack{\gamma:x\to z\\\gamma\ \mathrm{induced}}}|\gamma|d^{-|\gamma|}\le C/d\,.
\end{equation}
\end{lemma}
\begin{proof}
Following the idea of prescribing transitions in advance in Dozier~\cite[Section~2]{Dozier}, give each vertex~$\Delta$ slots, one per incident edge and the rest dummies. Rank them at each vertex. Start walks at~$x$ and~$z$, using the same rankings. At each step take the highest ranked nonreverse slot. Stop before a dummy or repetition. Call a vertex~$w$ of a given path a meeting if the walks follow its two arms to~$w$ and choose the same next slot there. We count only internal meetings and test even a fatal slot.

There are at most two meetings. Each determines the path by its two prefixes. Their order must be opposite on the two walks, or the later meeting would have intersecting arms. After a meeting the walks coincide until one stops, so that meeting is the last one for at least one walk.

Under independent uniform rankings an internal meeting on a path of length~$j$ costs~$\Delta^{-2}d^{2-j}$ for the arms and at least~$(\Delta-2)/\Delta$ at the meeting itself. Thus its probability is at least~$c d^{-j}$. Sum over the~$j-1$ internal vertices, use~$j\le2(j-1)$ for~$j\ge2$ and add the possible single edge.

For induced paths, meaning paths without edges between nonconsecutive vertices, give each vertex an independent uniform priority in~$[0,1]$. Independently at each vertex flip a fair coin to use either a private independent ranking or the increasing order of target priorities, with private priorities for dummy slots. Ask that the two predecessors of~$w$ use target priorities and that~$w$ use a private ranking. This has probability~$1/8$.

Condition on the other coins and on priorities of the path vertices. Every competitor to a required target lies off the path, by inducedness and the reverse exclusion. For an off-path priority tested against several thresholds~$u_i$, its success probability is~$1-\max_i u_i\ge\prod_i(1-u_i)$. We may thus give it independent copies for a lower bound. After this replacement and averaging over the path priorities, choices of distinct targets are independent. Each costs the usual reciprocal number of slots, except that the two choices targeting~$w$ require its priority to be least among at most~$2\Delta-1$ priorities. Including the private ranking at~$w$ gives probability at least~$cd^{1-j}$ for each internal meeting. Sum as before.
\end{proof}

\subsection{Two bounds under arbitrary pinning}

\begin{lemma}\label{lem:crude}
The following estimates hold in both models under every further pinning.
\begin{enumerate}[label=(\roman*)]
 \item At signal strength~$0<r\le64$ and any additional tilt of size at most~$r_*/2$, $Z_j\le e^{-cr_*j}$ at forward queries and~$1+\sum_{l\ge1}S_l\le C/r_*$, for either choice of orders.
 \item For uniform orders and tilts of size at most~$c/\sqrt N$ we have~$1+\sum_{l\ge1}S_l\le C\sqrt N$ for~$0\le r\le64$.
\end{enumerate}
Here~$r_*=\min(r,1)$ and~$C,c>0$ are absolute.
\end{lemma}
\begin{proof}
Part~(i) follows by summing a geometric series in~\eqref{eq:row}, since~\eqref{eq:islack} or~\eqref{eq:slack} gives~$\sum_i K_i\le1-cr_*$.

For~(ii), from a forward query let~$I_j$ be the probability that a uniform proposal before deletions traces a simple path of length~$j$ in Ising, an induced one in hard-core. These probabilities decrease. Summing Lemma~\ref{lem:pair} over endpoints gives~$\sum_{j\ge1}j I_j\le CN$. Hence~$I_k\le1/2$ at~$k=\lceil C_0\sqrt N\rceil$ for~$C_0$ large. In hard-core a simple proposal with a chord survives with probability at most~$1/2$. At the earlier endpoint of the chord, its later endpoint must follow the proposed step in the permutation. Thus in either case survival to~$k$ has probability at most~$3/4$.

For~$\beta=c/\sqrt N$ the weights~$e^{-\beta/2}K_i$ satisfy~\eqref{eq:square}. This is immediate in Ising. In hard-core, increasing the parent activity by a factor~$e^\beta$ at fixed inputs increases~$p$ by at most this factor. Apply~\eqref{eq:walk} to the scaled weights. Thus~$Z_j\le e^{\beta j/2}$ for~$j\le k$ and~$Z_k\le e^{\beta k/2}\sqrt{3/4}\le9/10$ for small~$c$. Summing~\eqref{eq:row} in blocks of~$k$ levels gives~$1+\sum_{l\ge1}S_l\le Ck$.
\end{proof}

\section{Initial loss and remaining entropy}\label{sec:comparison}

We now use the influence bounds of Section~\ref{sec:paths} to prove~\eqref{eq:first} and~\eqref{eq:last}. The first step is to bound marginal entropy using only small tilts, since raising a hard-core activity may put it above the tree threshold.

\subsection{A comparison along a line of likelihood ratios}

Fix~$\xi\ll\pi$ on a finite binary product space, possibly with restricted support. The free coordinates are~$\F=\{i:0<p_i<1\}$. Use~$p_i,q_i,z_i,v_i,D_i$ as before and write~$\Ds=\Dkl{\xi}{\pi}$. Let the two spin values be~$\xlow<\xhigh$. We only need bounds on~\eqref{eq:defrow} for sites whose marginals we compare.

\begin{lemma}[Restricted field comparison]\label{lem:quad}
Let~$I\subseteq\F$ and~$R\ge1$. For~$i\in I$ and~$0\le u<1$ set
\begin{equation*}
 y_i(u,x)=1-u+u\frac{\xi_i(x)}{\pi_i(x)},\qquad
 h_i(u)=\frac{\log y_i(u,\xhigh)-\log y_i(u,\xlow)}{R(\xhigh-\xlow)}\,,
\end{equation*}
and put~$h_i(u)=0$ off~$I$. If~$\row_i(\pi_{h(u)})\le R$ for all~$i\in I$ and~$0\le u<s$, where~$0<s\le1$, then
\begin{equation}\label{eq:sharpquad}
 s\sum_{i\in I}D_i\le R\Ds\,.
\end{equation}
\end{lemma}
\begin{proof}
Consider~$G(u)=\log\E_\pi\prod_{i\in I} y_i(u,X_i)^{1/R}$. The law inside the logarithmic derivative is exactly~$\omega=\pi_{h(u)}$. Writing~$f_i=\partial_u\log y_i(u,X_i)$ and using~$\partial_u f_i=-f_i^2$, we obtain
\begin{equation*}
 R^2G''(u)=\Var_\omega\left(\sum_{i\in I}f_i\right)-R\sum_{i\in I}\E_\omega f_i^2\le0\,.
\end{equation*}
Indeed~$f_i$ is affine in~$X_i$. For its slopes~$w_i$, symmetry and~$2|w_iw_j|\le w_i^2+w_j^2$ bound the variance by~$R\sum_{i\in I}\Var_\omega f_i$. As~$G(0)=G'(0)=0$, we have~$G(u)\le0$. By~\eqref{eq:variational} and concavity of the logarithm on the support of~$\xi_i$,
\begin{equation*}
 R\Ds\ge\sum_{i\in I}\E_\xi\log y_i(u,X_i)\ge u\sum_{i\in I}D_i\,.
\end{equation*}
Let~$u\uparrow s$.
\end{proof}

If both one-site likelihood ratios lie in~$[1-\eta,1+\eta]$ for~$\eta\le1/2$, the fields have size~$O(\eta/R)$ all the way to~$s=1$. If the ratios are only bounded above by~$B$, stopping at~$s=1/2$ keeps~$|h_i|\le\log(1+B)/R$ for our two spin alphabets, even for a deterministic input marginal. This argument is related to restricted entropic independence~\cite[Proposition~39]{AJK}.

For changes of either spin alphabet we also use~$B_i=\one_{\{X_i=\xhigh\}}$ and~$\widehat\pi_h\propto e^{h\cdot B}\pi$. Thus~$\widehat\pi_h=\pi_{h/(\xhigh-\xlow)}$.

\subsection{The initial entropy loss}\label{sec:hctails}

Take either posterior~$\pi$ at~$0\le r\le64$, with any further pinning, and an arbitrary~$\xi\ll\pi$. Return to the marginal~$p_i$ in this entire system. At free sites
\begin{equation}\label{eq:free}
 1-p_i\ge c,\qquad
 p_i\asymp\begin{cases}1 &\text{for Ising},\\
 \lambda_i e^{-r}&\text{for hard-core}\end{cases}
\end{equation}
by the bound after~\eqref{eq:islack} and by~\eqref{eq:comparable}. In particular~$\sum_i p_i\le CN$ over free sites.

\begin{lemma}\label{lem:tails}
On the free sites, for some absolute~$B>2,C>0$ and all~$0<\epsilon\le1$,
\begin{align}
 \sum_{q_i>Bp_i}\big(\DB(q_i\Vert p_i)+|z_i|\big)&\le C D_*\,,\label{eq:huge}\\
 \sum_{\substack{q_i\le Bp_i\\ |z_i|>\epsilon p_i}}\frac{z_i^2}{p_i}&\le C\epsilon^{-2}D_*\,,\label{eq:medium}\\
 \sum_i\DB(q_i\Vert p_i)&\le C\big(D_*+\sqrt{ND_*}\big)\,.\label{eq:cubickl}
\end{align}
\end{lemma}
\begin{proof}
Order the sites arbitrarily. The chain rule and joint convexity of divergence give
\begin{equation*}
 D_*\ge\sum_i\DB(q_i\Vert \bar p_i),\qquad
 \bar p_i=\E_\xi\pi(X_i=1\mid X_{<i})\le C_0p_i
\end{equation*}
by~\eqref{eq:free} under further conditioning. On~$q_i>Bp_i$ the summand is at least
\begin{equation*}
 q_i\log(q_i/(C_0p_i))-q_i\ge\tfrac12 q_i\log(q_i/p_i)
\end{equation*}
for a large absolute~$B$, proving~\eqref{eq:huge}.

On~$I=\{i\in\F:q_i\le Bp_i\}$ put~$u_i=|z_i|/p_i$. For~$0<v\le B$ apply a field~$h_i=c_0v^3\operatorname{sign}(z_i)$ to the indicators on~$\{i\in I:u_i>v\}$, zero elsewhere. Along this tilt each selected mean moves by at most~$v p_i/2$, for small absolute~$c_0$, by Lemma~\ref{lem:cont}(ii). Thus~\eqref{eq:variational} gives
\begin{equation*}
 D_*\ge\int_0^1 \sum_i h_i(q_i-\E_{\widehat\pi_{sh}}B_i)\,ds
 \ge\tfrac12 c_0 v^4\sum_{i\in I:\,u_i>v}p_i\,.
\end{equation*}
The sum is zero for~$v>B$. Consequently for~$\epsilon\ge0$,
\begin{equation}\label{eq:response}
 \sum_{i\in I:\,u_i>\epsilon}p_i u_i^2
 \le 2\int_{\epsilon^2/2}^{\infty}\sum_{i\in I:\,u_i^2>y}p_i\,dy
 \le C\int_{\epsilon^2/2}^{\infty}\min\{N,D_*/y^2\}\,dy\,.
\end{equation}
Use the second bound in~\eqref{eq:response} for~\eqref{eq:medium}. At~$\epsilon=0$ the integral is~$O(\sqrt{ND_*})$. Since~$D_i\le z_i^2/v_i\le Cp_i u_i^2$, adding~\eqref{eq:huge} proves~\eqref{eq:cubickl}.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:first}]
With~$B$ from Lemma~\ref{lem:tails}, on~$I=\{i\in\F:q_i\le Bp_i\}$ both likelihood ratios are bounded since~$1-p_i\ge c$. Use~$s=1/2$ in Lemma~\ref{lem:quad}, with~$R=C\sqrt N$ in general or~$R=C/r_*$ for~$0<r\le64$. For large~$C$ the fields of size~$O(1/R)$ fit Lemma~\ref{lem:crude}(ii) or~(i), respectively. Thus~\eqref{eq:row}, \eqref{eq:sharpquad} and~\eqref{eq:huge} give~$\sum_i D_i\le C'R D_*$. The first choice and~\eqref{eq:cubickl} give~\eqref{eq:first} by averaging in~\eqref{eq:ratecost} and using Jensen's inequality.
\end{proof}

We record the second bound for use after further observations.
\begin{equation}\label{eq:splitnorm}
 \sum_i D_i\le C D_*/r_*\qquad(0<r\le64)\,.
\end{equation}

\subsection{The entropy at a fixed positive time}\label{sec:terminal}

\begin{proof}[Proof of~\eqref{eq:last}]
Keep the reveal probability at~$T$ and raise~$r$ from~$T\delta(T)$ to~$64$. By~\eqref{eq:derivative} and~\eqref{eq:splitnorm}, $-\partial_r F(T,r)\le C F(T,r)/r_*$. Thus~$F(T)\le C_T F(T,64)$. At this endpoint we show that every posterior satisfies
\begin{equation*}
 \Dkl{\xi}{\pi}\le C\A(\xi,\pi)\,.
\end{equation*}
Averaging and using~\eqref{eq:costdrop} will finish the proof.

\emph{A coupling.}
At each free site recode~$X_i$ so that one denotes occupation or the spin opposite to the observed sign. Its marginal satisfies~$p_i\asymp\ell_i$ and its conditional probability given the other sites is at most~$\ell_i$. A change at neighbor~$j$ alters this probability by at most~$\ell_i L$, where
\begin{equation*}
 (\ell_i,L)=\begin{cases}
 (\lambda_i e^{-64},1)&\text{for hard-core},\\
 (e^{-16+2\Delta\vartheta},4\vartheta)&\text{for Ising}.
 \end{cases}
\end{equation*}
Indeed the Ising log odds change by~$4\vartheta$ and the probability bounds its derivative in the log odds. These estimates hold under all further pins and~$\Delta L\max_i\ell_i\le1/4$ since~$\Delta\hc\le12$ and~$\Delta\vartheta\le2$.

Couple~$\xi,\pi$ to minimize expected Hamming distance. Given exteriors~$x_{-i},y_{-i}$, maximally coupling the two spins at~$i$ preserves both laws and all other disagreements. Hence by the triangle inequality the original disagreement probabilities~$e_i$ satisfy
\begin{equation*}
 e_i\le l_i+\ell_i L\sum_{j\sim i}e_j,\qquad
 l_i=\E_\xi|\xi(X_i=1\mid X_{-i})-\pi(X_i=1\mid X_{-i})|\,.
\end{equation*}

The convex function~$\psi_\ell(t)=t\log(1+t/\ell)$ handles both small and large discrepancies. For~$t=|u-v|$ and~$v\le\ell$, Taylor's formula gives
\begin{equation*}
 \DB(u\Vert v)\ge\int_0^t\frac{t-s}{\ell+s}\,ds\ge\tfrac t2\log(1+t/(2\ell))\ge\tfrac14\psi_\ell(t)\,.
\end{equation*}
For~$v=p_i\asymp\ell_i$ and~$\ell=\ell_i$ the reverse bound holds up to a constant. Use~$\DB(u\Vert v)\le Ct^2/\ell$ for~$t\le\ell$ and~$\DB(u\Vert v)\le u\log(u/v)$ with~$u=v+t\le2t$ otherwise.

By Jensen's inequality~$\psi_{\ell_i}(l_i)\le4A_i(\xi,\pi)$. Using~$\psi_\ell(2t)\le4\psi_\ell(t)$ and Jensen again with weights~$L\ell_j$ on neighbors and the remaining weight at zero gives
\begin{equation*}
 \psi_{\ell_i}(e_i)\le8A_i(\xi,\pi)+2\ell_i\psi_1\Big(L\sum_{j\sim i}e_j\Big)
 \le8A_i(\xi,\pi)+2\ell_i L\sum_{j\sim i}\psi_{\ell_j}(e_j)\,.
\end{equation*}
Sum over~$i$ and absorb the last term since~$2\Delta L\max_i\ell_i\le1/2$. As~$|z_i|\le e_i$, this proves~$\sum_i D_i\le C\A(\xi,\pi)$ under every further pinning. Induct on the number~$m$ of free sites. Revealing one uniform free site costs at most~$C\A/m$ by~\eqref{eq:chain} and leaves expected cost~$(1-1/m)\A$ by~\eqref{eq:costpin}. Induction bounds the remaining divergence by~$C(1-1/m)\A$, with zero divergence at~$m=0$. Here~$\A$ refers to the current pair.
\end{proof}

\section{The sharp entropy bound}\label{sec:rows}

Lemma~\ref{lem:crude}(i) gives an influence bound of order~$1/r$. To reach~$(1+O(\delta))/t$ we need a loss of about~$atm$ per block of~$m$ steps, compensating for the root factor~$a$. We take a second round of full observations to control the entropy where too many blocks miss this target.

\subsection{Blocks and static prefixes}

Choose a long block with~$tm\ll1$ and a much shorter depth~$K$ for comparison with a tree. With~$\delta$ from~\eqref{eq:parameters}, put
\begin{equation}\label{eq:scales}
 m=\left\lfloor\frac{\delta^{100}}t\right\rfloor,\quad
 \alpha=tm,\quad K=\lceil\delta^{-20}\rceil,\quad
 h_0=m+K+3,\quad j_0=\lceil\delta m\rceil\,.
\end{equation}
Test positions~$j_0\le j<m$ of the walk, reserving~$K+3$ steps for the last test. In Appendix~\ref{sec:tests} we need the boundary error~$K^{-1/2}$ smaller than the effect of one observation and the initial loss~$O(tm)$ smaller than the square of the regularity tolerance. The powers in~\eqref{eq:scales} ensure both. Uniformly as~$t\downarrow0$, $\alpha\asymp\delta^{100}$ and~$t h_0=\alpha(1+o(\delta))$. We write~$P_\delta$ in upper bounds for a quantity at most~$C\delta^{-C}$ with absolute constants, possibly different at each occurrence. In particular~$P_\delta t^\gamma=o(\delta^A)$ for any fixed~$\gamma>0$ and finite~$A$.

Use fixed orders when~$d\le\delta^{-2}$ and independent uniform orders when~$d>\delta^{-2}$. For each static forward query~$Q$ let~$E_Q(Y)$ be the event that its label is free and in the intersection of its query graph with~$\F$ some tilt of size at most~$r/2$ gives
\begin{equation}\label{eq:bad}
 Z_{h_0}(Q)> 1-(a-100\delta)\alpha\,.
\end{equation}
Take the order average before testing~\eqref{eq:bad}, allowing arbitrary such fields on the intersection. We take~$T$ small enough that~$a-100\delta\ge1/2$.

Take~$c>0$ small enough that~$d\sum_i K_i^2\le e^{-2cr}$ at every forward query by~\eqref{eq:islack} and~\eqref{eq:slack}. For a static forward query~$Q$ of depth~$l\ge1$ from~$i$ use the static walk to set
\begin{equation}\label{eq:weights}
 w_{iQ}=a t e^{-crl}\fp_i(Q^{(l)}=Q),\qquad
 \sum_Q w_{iQ}\le a t\sum_{l\ge1}e^{-crl}\le C/\delta\,.
\end{equation}
The same bound holds for the total weight from all roots reaching any given vertex after a fixed number~$j$ of further uniform steps. Indeed, reversing the paths gives at most~$\Delta d^{l+j-1}$ choices, each of weight at most~$t e^{-crl}d^{-l-j}$ after order averaging.

\begin{proposition}\label{prop:row}
For every free vertex~$i$ outside
\begin{equation}\label{eq:badset}
 \B(Y)=\left\{i:\sum_Q w_{iQ}\one_{E_Q(Y)}>\delta^{4}\right\}
\end{equation}
and every~$\norm h_\infty\le r/2$,
\begin{equation}\label{eq:goodrow}
 \row_i(\pi_h)\le1+\sum_{l\ge1} S_l\le (1+C\delta)/t\,.
\end{equation}
\end{proposition}
\begin{proof}
Fix the record and tilt. Use the walk~\eqref{eq:phi} on the static tree, setting~$M_l=0$ once the path dies in the observed tree. By~\eqref{eq:islack} and~\eqref{eq:slack} the conditional mean of~$x_l x_{l+1}$ at a live forward query is at most~$1-c(x_l-1)^2$. Thus~$R_l$ decreases and~$\fe_i[M_l(x_l-1)^2]\le C(R_l-R_{l+1})$. Hence for any set of levels~$I$, Cauchy--Schwarz and telescoping give
\begin{equation*}
 \left|\sum_{l\in I}(S_l-R_l)\right|^2
 \le C\left(\sum_{l\in I}R_l\right)\sum_{l\in I}(R_l-R_{l+1})
 \le C'\sum_{l\in I}R_l\,.
\end{equation*}

\emph{The root factor.}
Each forward multiplier has conditional second moment at most one. Grouping the steps in pairs as in Ju, Liu and Yin~\cite[Appendix~A.1.1]{JLY} gives
\begin{equation*}
 S_{2j}=a\fe_i\prod_{q=1}^j(x_{2q-1}x_{2q})^2\le a\,.
\end{equation*}
By monotonicity, the sum of~$R_l$ over the first~$h_0$ positive levels is at most twice the sum over the even ones plus~$R_1$. Comparing to~$S_l$ on those even levels gives
\begin{equation}\label{eq:forward}
 \sum_{l=1}^{h_0}R_l\le a h_0+C\sqrt{h_0}\,.
\end{equation}

\emph{Summing the losses.}
Put~$B_l=\fe_i[M_l\one_{E_{Q^{(l)}}(Y)}]$, counting zero on death. The conditional second moment bound~$e^{-2cr}$ gives~$\fe_i M_l^2\le C e^{-2crl}$. By Cauchy--Schwarz and~\eqref{eq:weights},
\begin{equation*}
 \left(t\sum_{l\ge1}B_l\right)^2
 \le\left(t\sum_{l\ge1}e^{crl}\fe_i M_l^2\right)
 \frac1a\sum_Q w_{iQ}\one_{E_Q(Y)}
 \le C\delta^3\,.
\end{equation*}
At every other live query the expected multiplier for the next~$h_0$ steps is at most~$1-(a-100\delta)\alpha$ by~\eqref{eq:bad}. On summing over all starting levels, only the first~$h_0$ terms remain on the right.
\begin{equation*}
 (a-100\delta)\alpha\sum_{l\ge1}(R_l-B_l)
 \le\sum_{l\ge1}(R_l-R_{l+h_0})=\sum_{l=1}^{h_0}R_l\,.
\end{equation*}
Since~$th_0=\alpha(1+o(\delta))$, \eqref{eq:forward} gives~$t\sum_l R_l\le1+C\delta$. Comparing with~$S_l$ on all levels costs~$O(\sqrt t)$ after multiplication by~$t$, proving~\eqref{eq:goodrow}.
\end{proof}

\subsection{Two rounds of full observations}\label{sec:two}

A rare failure of the row estimate can coincide with a large discrepancy~$z_i$. Bounding the failure probability alone would give an error proportional to~$n$. To get an error proportional to entropy, we reveal more of the same sample and then randomize the round labels while keeping the final discrepancies fixed.

Call the full observations~$S$ red. Independently on every vertex outside~$S$, reveal its value with probability~$\theta=t^{3/2}$, and call the new set~$S'$ blue. Keep the signals~$\mathcal J$ unchanged. Put
\begin{equation}\label{eq:merge}
 Y'=(S\cup S',X_{S\cup S'},\mathcal J),\qquad
 \zeta=\frac{(1-t)\theta}{t+(1-t)\theta}\,.
\end{equation}
Given~$Y'$, each full observation is independently blue with probability~$\zeta$. Indeed, even given~$X$, the color probabilities depend only on membership in the union. This uses the draws at forced sites. Both pooled posterior laws are therefore independent of the colors. Use primes for quantities after this round.

\begin{proposition}[Block tests]\label{prop:tests}
There are events~$V_Q$ of the colored records, one per static forward query, with
\begin{align}
 \Prob(E_Q(Y)\cap V_Q^c\mid Y')&\le \sqrt t\,P_\delta,\label{eq:thin}\\
 \sum_{i,Q}w_{iQ} b_i\Prob(E_Q(Y)\cap V_Q\mid Y)
 &\le P_\delta\Big(\sqrt t\sum_i b_i+D_Y\Big)\label{eq:fresh}
\end{align}
for all weights~$0\le b_i\le p_i$ chosen given~$Y$ and zero off~$\F$.
\end{proposition}

Appendix~\ref{sec:tests} constructs the tests. The first estimate uses the random colors of a fixed pool, the second the fresh observations given the first record.

\subsection{The cost at exceptional roots}

\begin{proposition}\label{prop:exceptional}
Under Proposition~\ref{prop:tests}, for sufficiently small absolute~$T$ and~$0<t\le T$,
\begin{equation}\label{eq:exception}
 \E_Y\sum_{i\in\B(Y)\cap\F}\DB(q_i\Vert p_i)
 \le t^{-1/2}P_\delta F(t)\,.
\end{equation}
\end{proposition}
\begin{proof}
By~\eqref{eq:huge} we may restrict to free sites with~$q_i\le Bp_i$. At such sites~$D_i\asymp z_i^2/p_i$ by~\eqref{eq:free} and the second derivative of Bernoulli divergence.

\emph{The change of reference law.}
Given~$Y$, mix the reference posteriors~$\pi'$ using the input probabilities of the new observations, obtaining~$\eta=\E[\pi'\mid Y]$. Applying the same posterior sampling rule to the reference observations gives~$\pi$. Thus by data processing~$\Dkl{\eta}{\pi}$ is at most the divergence of the new records, namely~$D_Y-\E[D_{Y'}\mid Y]$. Reveal up to time~$\theta$ with signals fixed. By~\eqref{eq:derivative} and~\eqref{eq:splitnorm}, the rate of entropy loss is at most~$CD_Y/r$ throughout. Applying~\eqref{eq:splitnorm} again, with~$\eta_i=\E[p_i'\mid Y]$, gives
\begin{equation}\label{eq:mean}
 \sum_i\DB(\eta_i\Vert p_i)\le C\Dkl{\eta}{\pi}/r\le C\theta D_Y/r^2\,.
\end{equation}

\emph{One test.}
At a retained site split~$z_i=\eta_i-p_i+\E[z_i'\mid Y]$. We have~$\eta_i\le \theta q_i+C p_i\le C'p_i$ since~$p_i'\le C p_i$ off the blue set by~\eqref{eq:free}. Hence~$(\eta_i-p_i)^2/p_i\le C\DB(\eta_i\Vert p_i)$. The part~$J_i'=|z_i'|\one_{\{q_i'>Bp_i'\}}$ has conditional expectation at most~$q_i+\eta_i\le Cp_i$. For the remainder~$L_i'=|z_i'|-J_i'$,
\begin{equation*}
 (L_i')^2/p_i\le C\min\{D_i',p_i\}
\end{equation*}
by~\eqref{eq:free}, with zero left side on fixed sites. Put~$b_i=\E[\min\{D_i',p_i\}\mid Y]$ on retained sites and zero elsewhere. Squaring the split, using Cauchy--Schwarz separately on~$V_Q$ and its complement for~$L_i'$, gives
\begin{equation}\label{eq:splitstep}
 D_i\le C\left(\DB(\eta_i\Vert p_i)+\E[J_i'+D_i'\one_{V_Q^c}\mid Y]
                +b_i\Prob(V_Q\mid Y)\right).
\end{equation}

Multiply~\eqref{eq:splitstep} by~$w_{iQ}\one_{E_Q(Y)}$, sum and average. For the term with~$\one_{V_Q^c}$ first condition on~$Y'$. The cost~$D_i'$ is then fixed, so~\eqref{eq:thin} applies. For the last term use~\eqref{eq:fresh} with~$\sum_i b_i\le C D_Y/r$ by~\eqref{eq:splitnorm} and the chain rule. Since~$\sum_i J_i'\le C D_{Y'}$ by~\eqref{eq:huge} and~$\E D_{Y'}\le F(t)$, using~\eqref{eq:badset}, \eqref{eq:mean} and~\eqref{eq:weights} bounds the exceptional cost by
\begin{equation*}
 P_\delta\left(\frac{\theta}{r^2}+1+\frac{\sqrt t}{r}\right)F(t)
 \le t^{-1/2} P_\delta F(t)\,.\qedhere
\end{equation*}
\end{proof}

\subsection{The leading coefficient}\label{sec:finish}

\begin{proof}[Proof of~\eqref{eq:sharp} given Proposition~\ref{prop:tests}]
Sites with~$|z_i|>\delta^2p_i$ cost at most~$C\delta^{-4}D_Y$ by~\eqref{eq:huge}, \eqref{eq:medium} and~$D_i\le C z_i^2/p_i$. Charge exceptional roots by Proposition~\ref{prop:exceptional}. On the remaining free sites both likelihood ratios differ from one by at most~$C\delta^2$ since~$1-p_i\ge c$. With~$R=(1+C\delta)/t$ as in~\eqref{eq:goodrow}, the fields of Lemma~\ref{lem:quad} have size~$O(t\delta^2)\le r/2$ throughout. Thus Proposition~\ref{prop:row} allows~$s=1$ in~\eqref{eq:sharpquad}, giving a total of at most~$R D_Y$ there.

Averaging in~\eqref{eq:ratecost} and using~\eqref{eq:exception} yields
\begin{equation*}
 -tF'(t)\le (1+C\delta)\big(1+C\delta+Ct\delta^{-4}+\sqrt t\,P_\delta\big)F(t)\le(1+C'\delta)F(t)\,.
\end{equation*}
This completes Proposition~\ref{prop:rates} subject to the tests in Appendix~\ref{sec:tests}.
\end{proof}

\subsection{Dense antiferromagnets}\label{sec:dense-upper}

For the negative sign, the bound~$n^{3/2}$ begins to improve when~$\Delta-n/2$ exceeds order~$\sqrt n$. The largest eigenvalue of the negative adjacency matrix is at most~$n/2$, even if some degrees are much larger. Indeed, put~$J_{ij}=-\vartheta\one_{\{ij\in E\}}$. Keeping only pairs with~$w_iw_j<0$ gives
\begin{equation*}
 w^\top Jw\le\frac{\vartheta}{2}\left(\Big(\sum_i|w_i|\Big)^2-\Big(\sum_i w_i\Big)^2\right)
 \le\frac{n\vartheta}{2}\norm w_2^2\,.
\end{equation*}

Recall~$\rho=\max\{1,\sqrt n(1-n/(2\Delta))\}$ and put~$\gamma=\rho/\sqrt n$. We may assume~$\rho>24$, since Section~\ref{sec:entropy} handles bounded~$\rho$. Then~$\gamma=1-n/(2\Delta)$ and~$\vartheta\le1/(\Delta-2)$ gives~$\vartheta\Delta-1\le2\vartheta\le6/\Delta<12/n$. Hence
\begin{equation}\label{eq:dense-eigen}
 1-\frac{n\vartheta}{2}=\gamma-\frac{n}{2\Delta}(\vartheta\Delta-1)\ge\gamma-\frac{12}{n}\ge\frac\gamma2\,.
\end{equation}

\paragraph{A covariance estimate.}
Fix the pins and an arbitrary field~$h$. Put~$M_i=\E[X_i\mid X_{-i}]$ and~$R_i=X_i-M_i$. At free sites~$M_i=\tanh(h_i+(JX)_i)$, and at pins it is constant. Since the slopes of~$\tanh$ lie in~$[0,1]$, comparing two independent copies gives
\begin{equation*}
 \Var M_i\le\Cov(M_i,(JX)_i)\,.
\end{equation*}
Also~$|\E M_iR_j|\le\vartheta$. Given~$X_{-j}$, the conditional expectation of~$M_iR_j$ is the slope of~$M_i$ in~$X_j$ times~$1-M_j^2$. The slope has size at most~$|J_{ij}|$ and the product vanishes at pins.

Summing over~$i$ with~$X=M+R$ and~$\tau=\sum_i\Var M_i$, we get
\begin{equation*}
 \tau\le\E[(M-\E M)^\top J(M-\E M)]+\sum_{i,j}J_{ij}\E M_i R_j
 \le\frac{n\vartheta}{2}\tau+(n\vartheta)^2\,.
\end{equation*}
Thus~$\tau\le C/\gamma$ by~\eqref{eq:dense-eigen}. The residual covariance has absolute row sums at most~$1+n\vartheta$ since~$\E R_iR_j=-\E M_iR_j$ off the diagonal. Hence
\begin{equation*}
 \Var_{\pi_h}(w\cdot X)\le 2(\tau+1+n\vartheta)\norm w_2^2\le(C/\gamma)\norm w_2^2\,.
\end{equation*}

\paragraph{Two stages of decay.}
In the proof of Lemma~\ref{lem:quad} take all free sites, $s=1/2$ and~$R=C'/\gamma$. By the spin bound after~\eqref{eq:islack} the likelihood ratios and hence the tilts are bounded. Free spin variances thus stay bounded below. For large~$C'$ the last display gives~$\Var(\sum f_i)\le R\sum\Var f_i$ for the affine functions there, proving~$\sum_i D_i\le2R D_Y$. By~\eqref{eq:ratecost}, $-F'(t)\le CH/\gamma$ for~$0<t\le T$. Thus~$F(s)\ge H/2$ for~$s=c_0\gamma$ with~$c_0<T$ sufficiently small. The same integration as in~\eqref{eq:interpolate} now gives~$\A\ge c\gamma H$.

Since~$H_k\le Cn$, the new bound and~\eqref{eq:entropy} give the drift in Section~\ref{sec:entropy} with~$B(x)=x\max\{\gamma,\sqrt{x/n}\}$, after adjusting~$c$. The two rates agree at~$n\gamma^2=\rho^2$. Thus the number of steps to entropy~$1/32$ is at most
\begin{equation*}
 1+\frac nc\left(\int_{1/32}^{\rho^2}\frac{dx}{\gamma x}
       +\int_{\rho^2}^\infty\frac{\sqrt n\,dx}{x^{3/2}}\right)
 =O\big(n^{3/2}\log(1+\rho)/\rho\big)\,.
\end{equation*}

\section{Matching lower bounds}\label{sec:lower}

At criticality we seek a large variance for the magnetization in Ising and the occupation imbalance in hard-core. At high degrees we also track the decay of a biased start.

\paragraph{The variational bound.}
Both chains are irreducible on their supports. For hard-core we may first empty the set and then build any feasible configuration. Each update~$Q_i$ is an orthogonal projection on~$L^2(\mu)$, so the spectrum of~$P$ lies in~$[0,1]$. For any nonconstant~$f$, the relaxation time satisfies
\begin{equation}\label{eq:rayleigh}
 \trel=\frac1{1-\lambda_2(P)}\ge\frac{\Var_\mu f}{\mathcal E(f)},\qquad
 \mathcal E(f)=\langle f,(I-P)f\rangle_\mu=\frac1n\sum_i\E_\mu\Var_\mu(f\mid X_{-i})\,.
\end{equation}
Start where a second eigenfunction of sup norm one has absolute value one. At~$k=\tmix$ its expectation differs from its stationary mean by~$\lambda_2(P)^k\le1/2$. Bernoulli's inequality and \mbox{$-\log(1-1/x)\le1/(x-1)$} for~$x>1$ imply
\begin{equation}\label{eq:tmrel}
 \tmix\ge\max\{\trel/2,(\trel-1)\log2\}\,.
\end{equation}

\subsection{Ising susceptibility}\label{sec:susc}

For the ferromagnet on an~$m$-vertex graph with coupling~$\vartheta=\atanh(1/d)$, write~$b=1/d$, $M_U=\sum_{i\in U}X_i$, $C_{uv}=\E_\mu X_uX_v$ and~$\chi=\Var_\mu(M_V)/m=m^{-1}\sum_{u,v}C_{uv}$ by spin symmetry. For an edge set~$D$ let~$\partial D$ denote its odd-degree vertices. Expanding~$e^{\vartheta X_iX_j}=\cosh\vartheta(1+bX_iX_j)$ and summing over spins gives, for~$u\ne v$,
\begin{equation}\label{eq:even}
 C_{uv}=\frac{\sum_{\partial D=\{u,v\}} b^{|D|}}{\sum_{\partial D=\varnothing} b^{|D|}}\,.
\end{equation}
Write~$Z_G(b)$ for the denominator. Adding an edge~$uv$ multiplies it by~$1+bC_{uv}\in[1,1+b]$ by separating terms using the new edge.

Sample an even edge set~$D$ with weight~$b^{|D|}$, and let~$V(D)$ be its incident vertices. Adding a simple path from~$u$ to~$v$ avoiding~$V(D)$ gives a term of the numerator of~\eqref{eq:even}. The component of~$u$ recovers the path uniquely. On a~$\Delta$-regular graph independently start a nonbacktracking walk at a uniform vertex with a uniform first step. Let~$p_l$ be the probability that the first~$l+1$ vertices are distinct and avoid~$V(D)$. Every oriented simple path of length~$l\ge1$ has prefix probability~$1/(m\Delta d^{l-1})$. Summing the injection over ordered pairs gives
\begin{equation}\label{eq:chi}
 \chi\ge1+a\sum_{l\ge1}p_l\,.
\end{equation}
The oriented edge is uniform at every step, since each has~$d$ admissible predecessors, each with transition probability~$1/d$.

\begin{lemma}\label{lem:susc}
For~$m\ge64$, $3\le\Delta\le m-1$ and either~$m$ even or~$\Delta=m-1$, there is a simple~$\Delta$-regular graph on~$m$ vertices, bipartite if~$2\Delta\le m$, with
\begin{equation*}
 \chi\ge(3/32)a^2\sqrt m\,.
\end{equation*}
\end{lemma}
\begin{proof}
Write~$s=\sqrt m$, $L=\lfloor s/3\rfloor$ and~$N=m\Delta/2$. We count walks with an unused auxiliary edge. The fraction~$W=1-|D|/N$ of edges outside~$D$ satisfies~$\E W\ge1/(1+b)\ge2/3$ on every graph by the edge addition formula. We will obtain
\begin{equation}\label{eq:short}
 \Prob(\text{a repeat by step }l)\le2l(l-1)/m\quad (l\le L),\qquad
 \E[W|D|]\le2\E\chi\,.
\end{equation}

For~$2\Delta\le m$ take a uniform simple~$\Delta$-regular bipartite graph on two fixed parts of size~$m/2$. Such graphs exist by taking~$\Delta$ disjoint cyclic matchings. Given edges~$xy,uv$ with~$x,u$ on the left, switch them to~$xv,uy$ if both are absent. Otherwise leave the graph unchanged. For fixed~$x,y$ an output without~$xy$ has at most~$\Delta^2$ inverse choices, the neighbors of~$x,y$. If~$xy$ remains, there are at most~$2\Delta^2$ choices since~$u$ or~$v$ must neighbor~$y$ or~$x$, respectively.

\emph{Walk repeats.}
Given a simple walk prefix the graph is uniform among those containing the prefix. Test an edge~$xy$ from the current vertex to an earlier one other than its predecessor. At least~$N-l\ge3N/4$ auxiliary edges~$uv$ lie off the prefix, so switching preserves the prefix. The chance of the edge followed by a step along it is thus at most~$2\Delta^2/((N-l)d)\le8/m$. A first repeat at step~$j$ can revisit only the times~$j-4,j-6,\ldots$ by bipartiteness and nonbacktracking. There are at most~$(j-1)/2$ choices, hence at most~$l(l-1)/4$ pairs in all.

\emph{Even sets.}
Mark~$xy\in D$ and take~$uv\notin D$. Delete~$xy$ from~$D$ whether or not the graph changes. The resulting set has odd endpoints~$x,y$. For each inverse choice the original weight~$b^{|D|}/Z_G(b)$ is at most~$ba^2$ times the output weight by the edge addition formula, and just~$b$ times that weight for unchanged graphs. Thus~$\max(2,a^2)\le9/4$ gives
\begin{equation*}
 N\E[W|D|]\le\tfrac94 b\Delta^2\,\E\sum_{x\ \text{left},\,y\ \text{right}} C_{xy}
 \le\tfrac94 b\Delta^2\,m\E\chi/4\le2N\E\chi\,.
\end{equation*}
The middle inequality is the nonnegativity of the variance of the difference of the two spin sums.

For~$2\Delta>m$ take any simple regular graph of the required degree. For even~$m$ use cyclic shifts~$\pm1,\ldots,\pm\lfloor\Delta/2\rfloor$ and the antipodal matching if needed. For odd~$m$ take the complete graph. A repeat costs at most~$1/d\le4/m$ per pair of nonadjacent times. Deleting a marked edge of~$D$ gives~$\E|D|\le b\sum_{xy\in E} C_{xy}\le bm\chi/2$, proving~\eqref{eq:short}.

To bound~$\E p_l$ from below, count each success with weight~$W\le1$. By uniformity of each walk position and~$|V(D)|\le|D|$,
\begin{equation*}
 \E p_l\ge\E W-\Prob(\text{a repeat by step }l)-\frac{l+1}m\E[W|D|]\,.
\end{equation*}
Sum~\eqref{eq:short} in this bound for~$1\le l\le L$. Since~$L^2/m\le1/9$ and~$L(L+3)/m\le1/4$, \eqref{eq:chi} gives
\begin{equation*}
 \frac{\E\chi}a\ge\frac23+\left(\frac23-\frac2{27}\right)L-\frac{\E\chi}4
 \ge\frac{16s}{81}-\frac{\E\chi}4\,.
\end{equation*}
Hence~$\E\chi\ge as/7>(3/32)a^2s$ since~$a\le3/2$.
\end{proof}

\subsection{Connectivity and exact degree}

\begin{proof}[Ferromagnetic lower bound in Theorem~\ref{thm:main}]
On a connected graph every vertex~$i$ has a neighbor~$j$ with~$C_{ij}\ge b$. Indeed, deleting the edge leaves correlation~$c\ge0$ by~\eqref{eq:even}, and restoring it gives~$(c+b)/(1+cb)$. Predicting~$X_i$ by~$C_{ij}X_j$ costs mean square error~$1-C_{ij}^2$. Conditioning on all other spins can only improve this, so~\eqref{eq:rayleigh} gives for nonempty~$U$
\begin{equation}\label{eq:varmag}
 \trel\ge\frac{n\Var_\mu M_U}{(1-b^2)|U|}\ge n\,.
\end{equation}
For~$n\le64$, take a star with~$\Delta$ leaves and extend one leaf by a path to reach~$n$ vertices. By~\eqref{eq:tmrel}, $\tmix\ge n/2\ge n^{3/2}/16$.

For~$n\ge65$ take~$m=n$ if~$n=\Delta+1$ and~$m=2\lfloor n/2\rfloor$ otherwise. In the graph of Lemma~\ref{lem:susc} choose a component~$U$ of largest susceptibility. By independence it has~$\Var M_U/|U|\ge(3/32)a^2\sqrt m$. Subdivide any edge~$uv$ of this component by~$n-|U|$ new vertices. This gives a connected graph of maximum degree exactly~$\Delta$. Summing out the new spins multiplies the old weight, up to a constant, by
\begin{equation*}
 \frac{1+b^{n-|U|+1}X_uX_v}{1+bX_uX_v}\in[1/(1+b),1/(1-b)]\,,
\end{equation*}
since the expansion along the path retains only the empty and full edge sets. Thus by symmetry~$\Var M_U$ retains a fraction at least~$(1-b)/(1+b)=e^{-2\vartheta}$.

On the final graph~\eqref{eq:varmag} and~$e^{-2\vartheta}/(1-b^2)=a^{-2}$ give~$\trel\ge(3/32)n\sqrt{n-1}$. Since~$\trel\ge n$, we have~$\trel-1\ge(1-1/n)\trel$. By~\eqref{eq:tmrel}, \mbox{$\tmix/n^{3/2}\ge(3/32)(1-1/n)^{3/2}\log2>1/16$}.
\end{proof}

\subsection{Bipartite Ising graphs}\label{sec:bipartite-ising}

Reversing all spins on one side of a bipartite graph exchanges monochromatic and bichromatic edges. Since~$\beta_-\beta_+=1$, the new antiferromagnetic weight equals the original ferromagnetic weight times~$\beta_-^{|E|}$. The reversal acts coordinatewise, so it conjugates each conditional update. The two mixing times are equal. Recall that~$\rho=\max\{1,\sqrt n(1-n/(2\Delta))\}$.

\begin{proof}[Antiferromagnetic lower bound for~$2\Delta\le n$]
Set~$q=\lfloor n/2\rfloor\ge\Delta$ and~$m=2q$. Take the regular bipartite graph of Lemma~\ref{lem:susc}, with ferromagnetic susceptibility~$\chi\ge c\sqrt m$. For~$m<64$ take~$K_{\Delta,\Delta}$ and isolates, using~$\chi\ge1$. Add one isolated vertex if~$n$ is odd. For the original~$m$ vertices~$U$, $\mathcal E(M_U)\le m/n$ since each conditional variance is at most one. Equations~\eqref{eq:rayleigh} and~\eqref{eq:tmrel} now give~$\tmix\ge n\chi/2\ge c n^{3/2}$, as required since~$\rho=1$.
\end{proof}

\subsection{The two magnetizations}\label{sec:dense-lower}

When~$n<2\Delta$ a~$\Delta$-regular bipartite graph cannot fit on~$n$ vertices. Take the complete bipartite graph~$K_{\Delta,n-\Delta}$. Its maximum degree is exactly~$\Delta$. Reverse the spins on the smaller side as in Section~\ref{sec:bipartite-ising} and start the resulting ferromagnetic chain with coupling~$\vartheta$ from all plus. By spin symmetry the larger side has positive magnetization with probability at most~$1/2$ in equilibrium. We estimate how long this probability stays above~$3/4$ from our starting state.

\begin{proof}[Antiferromagnetic lower bound for~$n<2\Delta$]
Let~$Z_k=(L_k,S_k)$ be the two spin sums after~$k$ updates, larger side first, both divided by~$\Delta$. This keeps the jump size at most~$2/\Delta<4/n$ even when the smaller side has one vertex. Put~$p=1/n$ and~$w=(n-\Delta)/\Delta$. An updated spin has conditional mean~$\tanh(\vartheta\Delta S_k)$ on the larger side and~$\tanh(\vartheta\Delta L_k)$ on the smaller side. Thus
\begin{equation*}
 \E[Z_{k+1}\mid Z_k]=T_{\vartheta\Delta}(Z_k),\qquad
 T_s(u,v)=(1-p)(u,v)+p\big(\tanh(sv),w\tanh(su)\big)\,.
\end{equation*}

Put~$\gamma=\rho/\sqrt n$, so~$1-w\le2\gamma$ and~$\gamma\le1/2$. We compare the process from below with
\begin{equation*}
 b_k=\sqrt\gamma\,e^{-6p\gamma k}(1,w)\,.
\end{equation*}
Indeed~$\vartheta\Delta\ge1$, and for~$0\le u\le\sqrt\gamma$ we have~$\tanh u\ge\tanh(wu)\ge wu-(wu)^3\ge(1-3\gamma)u$. Hence~$T_{\vartheta\Delta}(b_k)\ge(1-3p\gamma)b_k\ge b_{k+1}$ coordinatewise, using~$1-x\ge e^{-2x}$ for~$x\le1/2$ nonnegative.

Let~$z_0=Z_0=(1,w)$ and~$z_{k+1}=T_{\vartheta\Delta}(z_k)$. By monotonicity, $z_k\ge b_k$. The map has Lipschitz constant at most~$1+12p^2$, since~$\vartheta\Delta-1\le6/\Delta\le12p$. Thus~$r_k=\E\norm{Z_k-z_k}_2^2\le8$ satisfies by conditional variance and the jump bound
\begin{equation*}
 r_{k+1}\le(1+12p^2)^2 r_k+16p^2\le r_k+Cp^2\,.
\end{equation*}
For~$k<c(n/\gamma)\log(1+\rho)\le cn^{3/2}$ with~$12c\le1$ we have~$(b_k)_1^2\ge\gamma/(1+\rho)\ge1/(2\sqrt n)$. Consequently
\begin{equation*}
 \Prob(L_k\le0)\le r_k/(b_k)_1^2\le2Ck/n^{3/2}<1/4
\end{equation*}
for~$c$ small enough. Thus~$L_k>0$ has probability greater than~$3/4$ at time~$k$ and at most~$1/2$ in equilibrium. This gives~$\tmix\ge c n^{3/2}\log(1+\rho)/\rho$.
\end{proof}

\subsection{Hard-core occupation imbalance}\label{sec:imbalance}

A large difference between the occupation counts on the two sides of a symmetric bipartite graph gives a slow observable. Chen, Chen, Yin and Zhang~\cite[Section~5.2]{CCYZ} and Ju, Liu and Yin~\cite[Theorem~6.15]{JLY} use this symmetry at fixed degree. We obtain a bound uniform in~$\Delta$ by summing over all occupied sets on one side before estimating the weight on the other.

Give each of~$m$ labels~$\Delta$ half-edges and take a uniform perfect matching~$\omega$ of the~$L=m\Delta$ half-edges. Each matched pair at labels~$i,j$ contributes the edges~$i^+j^-$ and~$j^+i^-$. Keep a single copy of each edge, including~$i^+i^-$ when~$i=j$. The resulting simple bipartite graph has maximum degree at most~$\Delta$, and exchanging the two sides is an automorphism.

Let~$S,T$ be the occupied labels on the plus and minus sides, and put~$Y=|S|-|T|$. At~$\lambda=\hc$, write~$Z$ for the partition function and~$Z(E)$ for the unnormalized weight of an event. Assume~$L$ is even and~$M=m/\Delta$ is sufficiently large. We will prove
\begin{equation}\label{eq:averages}
 \E_\omega Z\le C M^{1/4}\Lambda^m,\qquad
 \E_\omega Z(Y\ge M^{3/4})\ge c M^{1/4}\Lambda^m,\qquad
 \Lambda=\frac{d^{2d}}{(d-1)^{d+1}(d+1)^{d-1}}\,.
\end{equation}
For some matching the event then has probability at least~$c/C$. Since the exchange of sides centers~$Y$, its variance is at least~$(c/C)M^{3/2}$.

\paragraph{The image of a set of half-edges.}
Write~$A,B$ for the half-edges of~$S,T$, respectively, and view~$\omega$ as the map taking each half-edge to its partner. Feasibility means~$\omega(A)\cap B=\varnothing$, so~$|S|+|T|\le m$. By symmetry it suffices for the upper bound to sum over~$k=|S|\le m/2$ and double the result. Put~$K=\Delta k$. For a prescribed~$K$-set~$U$, write
\begin{equation*}
 r=|A\cap U|,\qquad b=K-r,\qquad g=L-2K+r\,.
\end{equation*}
If~$\omega(A)=U$, the~$r$ half-edges in the intersection pair internally, the two differences pair bijectively, and the~$g$ half-edges outside the union pair internally. Thus~$N(r)=\Prob_\omega(\omega(A)=U)$ vanishes for odd~$r$, and for even~$r$,
\begin{equation}\label{eq:Rj}
 N(r)=\frac{(L/2)!\,r!\,g!\,b!\,2^b}{L!\,(r/2)!\,(g/2)!}\,.
\end{equation}

To sum over~$T$, give each half-edge of~$U$ a factor~$z$. At a vacant minus vertex any subset of its half-edges may be in~$U$. At an occupied vertex none may be in~$U$. This gives
\begin{equation*}
 Q(z)=(1+z)^\Delta+\lambda,\qquad C_q(j)=[z^j]Q(z)^q\,.
\end{equation*}
Taking coefficients separately on the~$k$ labels in~$S$ and the~$m-k$ others gives the exact identity
\begin{equation}\label{eq:rowexact}
 \E_\omega Z(|S|=k)=\binom mk\lambda^k
  \sum_{\substack{0\le r\le K\\r\ \mathrm{even}}}N(r)C_k(r)C_{m-k}(b)\,.
\end{equation}
For~$k\asymp M$ we will bound the sum over~$r$ by a Gaussian sum of width~$O(\sqrt M)$. The wider window of order~$M^{3/4}$ in~$k$ accounts for the critical slowdown.

\subsection{Centering the coefficients}

Choose~$z>0$ so that the number of selected half-edges has exactly the desired mean. The cost of this choice is convex. Its curvature comes from the same tangent inequality as the hard-core recursion.

Write~$\ell(x)=x\log x$ with~$\ell(0)=0$ and~$\mathcal H(x,y)=\ell(x+y)-\ell(x)-\ell(y)$. Put
\begin{equation}\label{eq:centering}
 h=\frac{\lambda}{Q(z)},\qquad p=\frac z{1+z},\qquad
 x=\frac{zQ'(z)}{Q(z)}=\Delta p(1-h)\,.
\end{equation}
As~$z$ increases from zero to infinity, $x$ increases from zero to~$\Delta$. Define
\begin{equation}\label{eq:tilt}
 R(x)=\Delta\log\frac{\Lambda z^x}{Q(z)}-x\log\lambda+d\mathcal H(x,\Delta-x)
\end{equation}
by continuity at the endpoints.

\begin{lemma}\label{lem:quartic}
The function~$R$ is convex, and for some absolute~$\epsilon>0$,
\begin{equation}\label{eq:quartic}
 R(x)\asymp(x-1)^4\quad (|x-1|\le\epsilon),\qquad
 R(x)\ge c|x-1|\quad (|x-1|\ge\epsilon).
\end{equation}
\end{lemma}
\begin{proof}
The terms involving~$dz/dx$ cancel by~\eqref{eq:centering}. With~$s=dp$ and~$D_d(s)=(1-s/d)^{-d}$,
\begin{align*}
 R'(x)&=\Delta\log z-\log\lambda+d\log\frac{\Delta-x}{x}
       =\log\frac z\lambda+d\log\left(1+\frac{\lambda}{(1+z)^d}\right),\\
 R''(x)\frac{dx}{d\log z}
 &=1-\frac{d^2p\lambda}{D_d(s)+\lambda}
 =\frac{D_d(s)-\lambda(ds-1)}{D_d(s)+\lambda}\ge0\,.
\end{align*}
The numerator is the gap above the tangent at one from Lemma~\ref{lem:slack}. At~$z=1/(d-1)$ we have~$s=x=1$, $h=1/\Delta$ and~$R(1)=R'(1)=0$. For~$|s-1|\le1/4$, both~$D_d$ and~$D_d''$ are of order one, as are~$ds/d\log z=s(1-p)$ and~$dx/d\log z=x(1-p+\Delta p h)$. Thus~$R''(x)\asymp(s-1)^2\asymp(x-1)^2$ in a fixed neighborhood of one. Integrate twice and use convexity outside.
\end{proof}

\begin{lemma}\label{lem:coef}
For~$q\ge1$, $0\le j\le\Delta q$ and~$B_q(j)=(1+\min\{j,\Delta q-j\})^{-1/2}$,
\begin{equation}\label{eq:coef}
 C_q(j)\le C B_q(j)\Lambda^q\lambda^{-j/\Delta}
 \exp\left(\frac d\Delta\mathcal H(j,\Delta q-j)-\frac q\Delta R(j/q)\right).
\end{equation}
For~$q$ sufficiently large and~$1\le j/q\le1+\epsilon$, the reverse bound holds up to a constant, even counting only outcomes with at most~$q/\Delta+2\sqrt{q/\Delta}$ occupied vertices.
\end{lemma}
\begin{proof}
Take~$x=j/q$. The factor after~$C B_q(j)$ in~\eqref{eq:coef} is~$Q(z)^q z^{-j}$ by~\eqref{eq:tilt}. At the endpoints its limit is the exact coefficient. Otherwise independently occupy each vertex with probability~$h$, then select each half-edge at vacant vertices independently with probability~$p$. For the occupation and selection counts~$H,D$,
\begin{equation}\label{eq:mixture}
 D\mid H\sim\operatorname{Bin}(\Delta(q-H),p),\qquad \E D=j,\qquad
 C_q(j)=Q(z)^q z^{-j}\Prob(D=j)\,,
\end{equation}
also with the same restriction on~$H$ on both sides of the last identity. Indeed each outcome has probability~$\lambda^H z^D/Q(z)^q$.

For fixed~$p,j$, the binomial mass at~$j$ is maximal at~$\lfloor j/p\rfloor$ trials by consecutive ratios, hence at most~$C/\sqrt{j(1-p)}$ by Stirling at a mode. Since~$1-x/\Delta=1-p+ph\le(1+\lambda)(1-p)$, this is~$O(B_q(j))$.

In the lower window~$h\le1/\Delta$ and~$p\asymp1/\Delta$. With probability at least~$3/4$, $|H-\E H|\le2\sqrt{q/\Delta}$. Then~$n=\Delta(q-H)\asymp\Delta q$ and~$|j-np|=\Delta p|H-\E H|\le C\sqrt q$. Hence~$\Prob(D=j\mid H)\ge c/\sqrt q$ by Stirling, since~$1-p\ge c$ and~$n\DB(j/n\Vert p)\le(j-np)^2/(np(1-p))=O(1)$. Use~\eqref{eq:mixture}.
\end{proof}

\subsection{The average partition function}

For even~$r$, the probability of a particular image can grow exponentially relative to uniform sampling. The two coefficients in~\eqref{eq:rowexact} more than offset this increase.

For~$1\le k\le m/2$ the table with rows~$(r,b)$ and~$(b,g)$ has both margins~$(K,L-K)$. The table of independent counts with the same margins has entries~$r_0=K^2/L=k^2/M$, $b_0=K-r_0$ twice, and~$g_0=L-K-b_0$. Summing over corresponding cells~$x,y$ gives
\begin{equation}\label{eq:paircost}
 J:=\mathcal H(K,L-K)-\mathcal H(r,b)-\mathcal H(b,g)
 =\sum_{x,y}\big(x\log(x/y)-x+y\big)\ge\sum_{x,y}(\sqrt x-\sqrt y)^2\,.
\end{equation}
The inequality follows from~$u\log u-u+1\ge0$ at~$u=\sqrt{x/y}$.

For even~$r$, applying Stirling's estimate in~\eqref{eq:Rj} gives
\begin{equation}\label{eq:Rbounds}
 N(r)\asymp\sqrt{b+1}\,\exp\left(-\mathcal H(K,L-K)+J/2\right)\,.
\end{equation}
In~$a!\asymp\sqrt{a+1}(a/e)^a$ take~$0^0=1$. The half-factorials cancel the square roots for~$L,r,g$ up to constant factors. The exponent is~$(\ell(r)+2\ell(b)+\ell(g)-\ell(L))/2$.

\begin{proof}[Proof of~\eqref{eq:averages}]
Put~$q=m-k$. The full summand~$T_{k,r}$ of~\eqref{eq:rowexact} satisfies
\begin{equation}\label{eq:term}
 T_{k,r}\le\frac{C\Lambda^m}{\sqrt k}\sqrt{1+b}\,B_k(r)B_q(b)
 \exp\left[-\left(\frac12-\frac1\Delta\right)J
 -\frac{kR(r/k)+qR(b/q)}{\Delta}\right].
\end{equation}
Indeed, apply Stirling to~$\binom mk$, \eqref{eq:Rbounds} to~$N(r)$ and Lemma~\ref{lem:coef} to both coefficients. The powers of~$\lambda$ cancel since~$r+b=\Delta k$. By~\eqref{eq:paircost} the entropy terms give
\begin{equation*}
 (1/\Delta-1)\mathcal H(K,L-K)+J/2
 +\tfrac d\Delta\big(\mathcal H(K,L-K)-J\big)=-(1/2-1/\Delta)J\,.
\end{equation*}
Whenever both coefficients are in the lower window of Lemma~\ref{lem:coef}, \eqref{eq:term} reverses up to a constant with the occupation restrictions there.

\emph{All configurations.}
By convexity in Lemma~\ref{lem:quartic}, the exponent is at most~$-J/6-MR(k/M)$ since~$(r+b)/m=k/M$.
Each of the three square-root factors changes by a ratio at most~$1+\sqrt J$ on replacing counts by their independent values, since~$|\sqrt x-\sqrt y|\le\sqrt J$ by~\eqref{eq:paircost}. As~$r_0\le b_0\le g_0$, absorbing~$(1+\sqrt J)^3$ into~$C e^{J/12}$ gives
\begin{equation}\label{eq:rsum}
 \sqrt{1+b}\,B_k(r)B_q(b)e^{-J/6}
 \le\frac{C}{\sqrt{1+r_0}}e^{-(\sqrt r-\sqrt{r_0})^2/12}\,.
\end{equation}
The right side sums to~$O(1)$ by integral comparison with~$u=\sqrt r$. Thus~\eqref{eq:term} and~\eqref{eq:rsum} bound the weight at~$k$ by~$C\Lambda^m k^{-1/2}e^{-MR(k/M)}$.

For~$|k-M|\le\epsilon M$, \eqref{eq:quartic} gives a sum of order at most~$\Lambda^m M^{1/4}$ on scaling~$k-M$ by~$M^{3/4}$. Outside this interval~$MR(k/M)\ge c(k+M)$. At~$k=0$ use~$(1+\lambda)^m\le\Lambda^m$ since~$R(0)\ge0$. Double the sum for~$k\le m/2$ by symmetry.

\emph{Large imbalances.}
Use the strip
\begin{equation}\label{eq:strip}
 2M^{3/4}\le k-M\le3M^{3/4},\qquad r_0-\sqrt M\le r\le r_0,\quad r\ \text{even}\,.
\end{equation}
In~\eqref{eq:strip}, $r/k$ and~$b/(m-k)$ both equal~$k/M+O(M^{-1/2})$. Thus both lie in the lower window of Lemma~\ref{lem:coef}, with costs~$R=O(1/M)$ by~\eqref{eq:quartic}. The occupation restrictions give~$|T|\le M+O(\sqrt M)$, forcing~$Y\ge M^{3/4}$. In this strip~$J=O(1)$ since each independent cell is at least~$cM$, changes by at most~$\sqrt M$, and~$x\log(x/y)-x+y\le(x-y)^2/y$. As~$k\asymp r\asymp M$ and~$b\asymp m\le Cg$, the reverse of~\eqref{eq:term} gives at least~$c\Lambda^m/M$ for each of~$\asymp M^{5/4}$ pairs.
\end{proof}

\begin{lemma}\label{lem:var}
For every~$\Delta\ge3$ and integer~$m\ge C\Delta$, there is a simple bipartite graph with~$m$ vertices on each side and maximum degree at most~$\Delta$ such that, at activity~$\hc$, the occupation imbalance~$Y$ satisfies
\begin{equation*}
 \Var_\mu Y\ge c(m/\Delta)^{3/2}\,.
\end{equation*}
\end{lemma}
\begin{proof}
For even~$m\Delta$ use~\eqref{eq:averages} and the symmetry argument following it. Otherwise apply the construction with~$m-1$ and add one isolate per side. Their contribution to~$Y$ is independent, so the variance cannot decrease.
\end{proof}

\subsection{From occupation counts to mixing}

\begin{proof}[Hard-core lower bound in Theorem~\ref{thm:main}]
Reserve a disjoint star with~$\Delta$ leaves. On the remaining vertices take the graph of Lemma~\ref{lem:var} with~$m=\lfloor(n-\Delta-1)/2\rfloor$ if~$n/\Delta$ is sufficiently large, leaving unused vertices isolated. In this case~$m\asymp n$, and for its imbalance~$Y$, \eqref{eq:rayleigh} and~\eqref{eq:tmrel} give
\begin{equation*}
 \mathcal E(Y)\le\frac{2m\lambda}n\le\frac C\Delta\,,\qquad
 \tmix\ge c\Delta(m/\Delta)^{3/2}\ge c'n^{3/2}/\sqrt{\Delta}\,.
\end{equation*}
For bounded~$n/\Delta$ even the padded star suffices, since any occupation indicator has~$\mathcal E(X_i)\le\Var_\mu X_i/n$ and hence~$\tmix\ge n/2$.

Only when~$n/\Delta\le(\log n)^2$ do we need a separate~$n\log n$ bound. Start with the larger side of the bipartition occupied. After~$k=\lfloor n\log n/4\rfloor$ steps the number of its untouched vertices has mean~$\asymp n^{3/4}$ and variance at most its mean, since~$(1-2/n)^k\le(1-1/n)^{2k}$. Thus at least~$n^{2/3}$ vertices remain occupied with probability tending to one. In equilibrium the expected count is at most~$n\lambda\le C(\log n)^2$, so the same event has probability tending to zero. The bound~$\tmix\ge n/2$ covers the finitely many remaining sizes.
\end{proof}

\clearpage
\appendix
\section{Block tests for the two models}\label{sec:tests}

For Proposition~\ref{prop:tests} we assign scores to observed sites before looking at their colors. A block losing too little derivative mass must have a small red score. To test for a small blue score we compare fresh observations with independent ones, allowing for a possible shortage of occupations in hard-core.

\subsection{Splitting the score}\label{sec:scoring}

For a fixed query let~$f_z(Y')$ be the score of~$z\in S\cup S'$ and recall~\eqref{eq:merge}. Let~$W_{\rm r},W_{\rm b}$ be the sums of these weights on the red and blue sites. We will prove in both degree ranges that
\begin{equation}\label{eq:score}
 \max_z f_z\le t P_\delta,\qquad E_Q(Y)\ \Longrightarrow\
 W_{\rm r}\le 2(a-100\delta)tm\,.
\end{equation}
Define the failure event by
\begin{equation}\label{eq:bluefail}
 V_Q=\{W_{\rm b}<2(a-50\delta)(1-t)\theta m\}\,.
\end{equation}
Given~$Y'$, put~$W=\sum_z f_z$. On~$E_Q\cap V_Q^c$,
\begin{equation*}
 W_{\rm b}-(1+\delta)\zeta W
 =[1-(1+\delta)\zeta]W_{\rm b}-(1+\delta)\zeta W_{\rm r}
 \ge c\delta\theta m
\end{equation*}
by the two thresholds and~$(1-\zeta)(1-t)\theta=\zeta t$. Thus the excess over the mean~$\zeta W$ is at least~$c\delta(\zeta W+\theta m)$. Since~$\Var(W_{\rm b}\mid Y')\le tP_\delta\zeta W$, Chebyshev bounds the probability by~$tP_\delta/(\delta^2\theta m)\le\sqrt t\,P_\delta$, proving~\eqref{eq:thin}.

\subsection{Paths with regular queries}

Use fixed orders at moderate degree~$d\le\delta^{-2}$ and uniform orders at high degree. Set~$\epsilon_0=\delta^{45}$. A uniform walk from a forward query fails if it dies within~$K$ steps or, in hard-core, visits a site with~$\lambda_v<(1-\epsilon_0)\hc$ by then, including at its start. Call the query regular at tolerance~$\epsilon$ if the failure probability is at most~$\epsilon$. Enlarging the graph with the same orders preserves regularity.

Fix~$Q$ on~$E_Q(Y)$. In the first query tree call a uniform path good if it survives through step~$m$ and all queries at positions~$j_0\le j\le m$ are regular at tolerance~$\epsilon_0$. For hard-core at high degree also require an induced path in~$G$. We claim
\begin{equation}\label{eq:manygood}
 \fp_Q(\text{good})\ge1-\delta\,.
\end{equation}
Indeed for the witnessing tilt the initial loss~$1-Z_{h_0}^2$ is at most~$3\alpha$. At an irregular query, stop the next~$K$ steps at the first failure. Death gives loss one, and a low activity gives loss at least~$c\epsilon_0$ by~\eqref{eq:slack} since at least one step remains. The loss at this query is thus at least~$c\epsilon_0^2$ by~\eqref{eq:walk}. Stopping on death or the first tested irregular query bounds their total probability by~$C\alpha/\epsilon_0^2$. In high-degree hard-core, survival with a chord is no more likely than death by the uniform order argument of Lemma~\ref{lem:crude}. This proves~\eqref{eq:manygood} since~$\alpha\le\delta^{100}$.

\paragraph{Transferring a hard-core marginal.}
For adjacent~$v,w$ in the free graph write~\mbox{$q(w\mid v)$} for the reference probability of occupation at~$w$ given vacancy at~$v$. Thus~$q(w\mid v)$ is the marginal in~$G[\F\setminus\{v\}]$ and~$p_w=(1-p_v)q(w\mid v)$ by exclusion. With the incoming slot~$wv$ suppressed, that graph contains every query reached by stepping from~$v$ to~$w$. If such a query has failure probability at most~$\epsilon$ through~$\lfloor K/2\rfloor$ steps, so does the larger graph. Fix orders there attaining this bound and compare to the critical forward tree by~\eqref{eq:prune}. Since~$dp=x^2$ for local marginals,
\begin{equation}\label{eq:transfer}
 |d q(w\mid v)-1|\le C\big(K^{-1/2}+(\epsilon_0+r)^{1/3}+\sqrt\epsilon\big)\,.
\end{equation}

\subsection{A single observation at moderate degree}\label{sec:small}

Let~$d\le\delta^{-2}$. We test all vertices at distance~$R$ below a walk position. To choose their scores we first calculate the squared mass loss from a single pin on a tree.

On a full forward tree put all messages at their critical fixed point, zero field for Ising and~$p=b=1/d$ for hard-core. Thus~$x=1$ and~$\omega=b$. Pin one vertex, at distance~$j$ from the root of this tree. For hard-core first take the pin vacant. Write~$\omega_j$ for the new weight at the root and~$Z$ for its derivative mass to any level strictly below the pin. Put~$\omega_0=0$. For~$j\ge1$,
\begin{equation*}
 \frac{\omega_j}{b}=\frac{1-v_j}{1-b^2v_j},\qquad
 v_j=\begin{cases}b^{2j}&\text{for Ising},\\ (-b)^j&\text{for hard-core}.\end{cases}
\end{equation*}
Indeed the absolute Ising magnetization is~$b^j$ by~\eqref{eq:isingrec}, giving the claim by~\eqref{eq:ipath}. For hard-core substitute in~$\omega_j/(1-\omega_j)=b(1-\omega_{j-1})/(1-b)^2$ from~\eqref{eq:odds}.

Multiply the mass~$Z$ by the root factor~$x$ and call the result~$C_j$. Only one child differs from its fixed point, so~$C_0=0$ and
\begin{equation*}
 C_j=\frac{\omega_j}{b}(1-b+b C_{j-1}),\qquad
 Z^2=C_j(1-b+b C_{j-1})\,.
\end{equation*}
Substitution gives~$C_j=(1-b^{e_j})/(1+b^{e_j+1})$ with~$e_j=j$ for Ising and~$e_j=2\lceil j/2\rceil$ for hard-core. Thus the squared mass loss is
\begin{equation}\label{eq:single}
 1-Z^2=\begin{cases}
 2a b^j+O(b^{2j})&\text{for Ising},\\
 a^2 b^j+O(b^{2j})&\text{for hard-core}.
 \end{cases}
\end{equation}
In hard-core an occupied pin removes its parent too, giving the vacant calculation one step closer to the root.

Let~$s$ indicate the higher spin value at the observation. Choose the distance and scores
\begin{equation}\label{eq:distance}
 R=1+\lceil\log_d(\delta^{-3})\rceil,\qquad
 w_s^*=(1-\delta)\begin{cases}
 2a d^{-R}&\text{for Ising},\\
 a^2 d^{s-R}&\text{for hard-core}.
 \end{cases}
\end{equation}
Since~$d^{1-R}\le\delta^3$ and~$d^R\le\delta^{-7}$, the loss in~\eqref{eq:single} exceeds~$w_s^*$ by at least~$c\delta d^{-R}$ in either model. In hard-core the fixed point mean with~$\Delta$ incoming messages is~$1/(d+1)$ by~\eqref{eq:odds}. In both models
\begin{equation}\label{eq:scoremean}
 d^R\left(\frac d{d+1}w_0^*+\frac1{d+1}w_1^*\right)=2a(1-\delta)\,,
\end{equation}
since the two scores coincide for Ising.

\subsection{Comparing a query with the tree}

List the endpoints of all~$R$-step nonreverse extensions from a walk position in the original slots. At tolerance~$2\epsilon_0$, regularity forces survival through depth~$2R+2$ since~$d^{-2R-2}>2\epsilon_0$. Thus the list consists of~$d^R$ distinct free vertices, called \emph{candidates}. Two routes meeting after a split would force a repetition within~$2R$ steps by following one and returning along the other.

These lists at regular positions on one walk are disjoint. Indeed, no strict ancestor of a center can be within distance~$R$ of a candidate. Appending a shortest path and cancelling immediate reversals would reach the ancestor within~$2R$ steps, with too few steps to go back through the incoming edge at the center.

For a longer walk leaving a given route of length~$R$, any first return by a different edge allows us to force a repetition or earlier death by prescribing at most~$R$ steps back along the route. This includes a return by a chord. For an off-route contact with a nonreverse edge to the route, prescribe that edge as well. Thus before step~$\lfloor K/2\rfloor$ the probability of a return or contact is at most~$2d^{R+1}\epsilon_0$.

\begin{lemma}\label{lem:local}
Suppose a forward query is regular at tolerance~$2\epsilon_0$ and~$z$ is one of its candidates.
\begin{enumerate}[label=(\roman*)]
 \item For hard-core, in the full reference law on the free graph, with activities~$\lambda_v e^{-r}$, we have
 \begin{equation}\label{eq:realmean}
 \left|p_z-\frac1{d+1}\right|\le\delta^2/d\,.
 \end{equation}
 \item In either model pin the spin at~$z$ with higher-value indicator~$s$ and intersect the query graph with the new free set. For every tilt of size at most~$r/2$ on the remaining graph and every~$k\ge R+2$ the forward mass at the query satisfies
 \begin{equation}\label{eq:realloss}
 1-Z_k^2\ge w_s^*\,.
 \end{equation}
\end{enumerate}
These statements hold for all sufficiently small absolute~$T$.
\end{lemma}
\begin{proof}
Write~$P=(y_0=y,\ldots,y_R=z)$ for the route to~$z$.

\emph{The hard-core marginal.}
For~$1\le i\le R$ the failure probability from~$y_i$ through~$\lfloor K/2\rfloor$ steps is at most~$2d^i\epsilon_0$ by conditioning on the prefix. Thus~\eqref{eq:transfer} gives~$d q(y_i\mid y_{i-1})=1+O(\delta^{10})$. Iterating the exclusion identity around the fixed point of~$p\mapsto(1-p)/d$ gives an error at~$z$ of at most~$d^{-R}+O(\delta^{10}/d)$, proving~\eqref{eq:realmean}.

\emph{The loss.}
Compare with the pinned critical tree at distance~$R$, using distance~$R-s$ for a vacant deletion in the hard-core calculation. The route is chordless by survival through depth~$2R+2$. In Ising the pin gives its predecessor exactly the prescribed shift~$\pm\vartheta$. Any other effect of the pin on the tree or its local fields requires a return to~$P$ or an off-route contact with a nonreverse edge to~$z$. For the unpinned walk through depth~$\lfloor K/2\rfloor$ these contacts and failures have probability at most~$C d^{R+1}\epsilon_0$ by the preceding argument. This is smaller than~$d^{-R-2}$, so the trees agree in shape through depth~$R+2$.

Conditioning on any surviving prefix through these levels costs a factor at most~$d^{R+2}$ in the error probability. Stop on the contacts and failures just described. Elsewhere the extra fields are bounded by~$\sqrt r+r/2$ for Ising and the log activity error by~$C(\epsilon_0+r)$ for hard-core. Hence~\eqref{eq:prune} bounds the change in~$x$ on the first~$R+2$ levels by
\begin{equation*}
 C\big(K^{-1/2}+(\epsilon_0+\sqrt r)^{1/3}+\sqrt{d^{2R+3}\epsilon_0}\big)=O(\delta^{10})\,.
\end{equation*}
Each~$K_i=x x_i/d$ changes by~$O(\delta^{10}/d)$. Telescoping the products of the substochastic transition matrices bounds the change in~$Z_{R+2}^2$ by~$C(R+2)\delta^{10}=o(\delta d^{-R})$. Now~\eqref{eq:single} and monotonicity in the depth give~\eqref{eq:realloss}.
\end{proof}

\subsection{The score at moderate degree}

Use the lists above at the tested positions, ignoring observations when forming them.

On a static walk from~$Q$, take the first full observation~$z$ in the tested lists, breaking ties by a fixed order. Erase this observation, keeping all signals. Give~$z$ weight~$w_{B_z}^*$ if the static query at the center is live and regular in the restored graph at tolerance~$2\epsilon_0$. Otherwise score zero. Average over walks to obtain~$f_z$.

Fix both rounds on~$E_Q$. In the red tree stop at the first pooled hit or on death, whichever comes first. Death covers any later red score since~$w_s^*\le1$. At a live center with a positive red score, erasing~$z$ from the red record alone gives a graph containing the restored graph, so the query is still regular. Reinstating~$z$ costs at least~$w_{B_z}^*$ in remaining loss by Lemma~\ref{lem:local}(ii). Thus the stopping bound after~\eqref{eq:walk} gives~$W_{\rm r}\le1-Z_{h_0}^2\le2(a-100\delta)\alpha$.

For fixed~$z$ there are at most~$a d^R$ possible centers by reversing extensions. Each is reached by a simple prefix at some~$j\ge j_0$ with probability at most~$C/j_0$ by~\eqref{eq:pair}. Thus
\begin{equation}\label{eq:maxscore}
 f_z\le C d^R w_1^*/j_0\le C d/j_0\le tP_\delta\,.
\end{equation}
This proves~\eqref{eq:score} at moderate degree.

\subsection{High degree}\label{sec:large}

Assume~$d>\delta^{-2}$, so~$1<a<1+\delta^2$. In Ising it suffices to count pins on the path. On a static path surviving through step~$m$, award two units to the first fully observed center~$v_j$ with~$j_0\le j<m$, if any. Each red award requires death by step~$m$ in the first tree. Since~$K_i\le1/d$, survival has probability at least~$Z_{h_0}$ and~$W_{\rm r}\le2(1-Z_{h_0})$. Also~$f_z\le C/j_0$ by~\eqref{eq:pair}, proving~\eqref{eq:score}.

\paragraph{Hard-core neighbors.}
For hard-core we also need nearly~$m$ expected occupations among distinct neighbors.

Use the same slots and orders for the static and first walks from~$Q$. For a static path~$v_0,\ldots,v_m$ put
\begin{equation}\label{eq:neighbors}
 U=\bigg(\bigcup_{j_0\le j<m}N_G(v_j)\bigg)\setminus\{v_0,\ldots,v_m\}\,.
\end{equation}
On any surviving path~$|U|\le dm$, as each incoming neighbor is excluded. We test a vertex of~$U$ only once, even if it has several neighbors on the path.

On~$E_Q(Y)$ the good paths~$\mathcal G$ from~\eqref{eq:manygood} satisfy
\begin{equation}\label{eq:high}
 \fe_Q\left[\one_{\mathcal G}\sum_{z\in U\cap\F}p_z\right]\ge(1-6\delta)m\,.
\end{equation}
To see this, let~$s_j$ be the conditional probability of~$\mathcal G$ given the walk and orders through arrival at~$v_j$. At least~$d s_j$ slots can continue to a good path, since the next slot is uniform. Each such target~$z$ is free and has~$p_z\ge(1-\delta)/d$ by~\eqref{eq:transfer} at the next regular query and~$p_{v_j}\le C/d$. Moreover~$z$ is adjacent to no earlier path vertex, since a good continuation must be induced. Thus these targets are distinct over all tested positions. Discard at most~$m+1$ targets on the path itself. Since
\begin{equation*}
 \fe_Q[\one_{\mathcal G}s_j]=\fe_Q s_j^2\ge\fp_Q(\mathcal G)^2\,,
\end{equation*}
the left side of~\eqref{eq:high} is at least~$(1-\delta)((m-j_0)(1-\delta)^2-(m+1)/d)$. Use~$j_0\le2\delta m$ and~$1/d<\delta^2$.

On every induced static path surviving through step~$m$, give one unit to the first qualifying full observation in a fixed order, if any. Every observation at a tested center qualifies. In~$U$ from~\eqref{eq:neighbors} only observations of occupation qualify. Other paths score zero. Average over static paths to obtain~$f_z$.

If the selected site is red, the path dies in the first query tree, so~$W_{\rm r}\le 1-Z_{h_0}^2$ by~\eqref{eq:walk} on~$E_Q(Y)$. There are at most~$\Delta+1$ possible centers at or adjacent to any~$z$. Each is reached by an induced prefix at some~$j\ge j_0$ with probability at most~$C/(d j_0)$ by~\eqref{eq:pair}. Hence
\begin{equation}\label{eq:maxneighbor}
 f_z\le C(\Delta+1)/(d j_0)\le tP_\delta\,.
\end{equation}

\subsection{The blue score in both degree ranges}

Fix~$Y$ with~$E_Q(Y)$. Use the good paths of~\eqref{eq:manygood}. On each good path define affine functions~$h_z(s)$ on~$[0,1]$ for free sites~$z$, zero except as follows.
\begin{itemize}
 \item At moderate degree take~$h_z(s)=w_0^*+(w_1^*-w_0^*)s$ on all candidate lists.
 \item At high degree in Ising take~$h_z(s)=2$ at the tested centers. In hard-core take~$h_z(s)=1$ at the tested centers and~$h_z(s)=s$ on~$U\cap\F$.
\end{itemize}
Set~$h_z=0$ on bad paths. Both choices satisfy
\begin{equation*}
 0\le h_z\le2,\qquad \sum_z h_z(p_z)\le Cm,\qquad
 \fe_Q\sum_z h_z(p_z)\ge2(a-10\delta)m\,.
\end{equation*}
The upper bound uses the list sizes and~\eqref{eq:free}. For the lower bound each moderate center contributes~$2a(1-\delta)+O(\delta^2)$ by~\eqref{eq:scoremean} and~\eqref{eq:realmean}. At high degree use~$a\le1+\delta^2$ and, for hard-core, \eqref{eq:high}. In both cases~$j_0\le2\delta m$.

\paragraph{An independent comparison.}
Give every site outside~$S$ an independent uniform arrival time on~$[0,1]$. Reveal arrivals through time~$\theta$. At each arrival generate the true indicator by comparing a fresh uniform variable to its current conditional input probability. For~$z\in\F$ use the same variable to form an ideal indicator~$B_z^0$ of mean~$(1-\delta)p_z$. The ideal observations are independent given~$Y$. Write
\begin{equation}\label{eq:deficit}
 e_z=\theta^{-1}\Prob(z\in S',\,B_z^0>B_z\mid Y)\quad(z\in\F)
\end{equation}
and set~$e_z=0$ elsewhere. In Ising all scores ignore the spin so these errors have no effect.

Put~$\widehat W=\fe_Q\sum_{z\in S'\cap\F}h_z(B_z^0)$. Its mean over the ideal observations is at least~$2(1-\delta)(a-10\delta)\theta m$ and at most~$C\theta m$ by the preceding bounds. Each independent summand after walk averaging is at most~$tP_\delta$ by~\eqref{eq:maxscore}, \eqref{eq:maxneighbor} and the high-degree Ising path count. As for~\eqref{eq:thin}, Chebyshev bounds the probability of a downward deviation of~$\delta\theta m$ by~$\sqrt t\,P_\delta$.

\paragraph{Score losses.}
Switching from ideal to true indicators loses at most~$\theta\sum_z e_z\fe_Q h_z'$ in expectation. For the remaining losses fix a good path and condition on a positive ideal contribution at~$z$.

At high degree no red observation qualifies and extra true hits cannot reduce the score. Another positive ideal contribution occurs with probability at most~$C\theta m$ by independence and~\eqref{eq:free}.

At moderate degree the chance of another blue site on any list is at most~$md^R\theta$. After erasing~$z$, each initially free vertex is lost with probability at most~$(\Delta+1)\theta$ through itself or a neighbor. Count a missing center as death. Averaging over local walks, the expected increase in failure probability is at most~$(K+1)(\Delta+1)\theta$. By Markov's inequality the chance of losing regularity at tolerance~$2\epsilon_0$ is at most this bound divided by~$\epsilon_0$. These bounds use only the other blue coins, which are independent of the ideal contribution.

By~\eqref{eq:scales} and~\eqref{eq:distance} these probabilities are~$O(\sqrt t\,P_\delta)$. Summing gives expected loss at most~$\sqrt t\,P_\delta\theta m+\theta\sum_z e_z\fe_Q h_z'$. The ideal mean exceeds the threshold in~\eqref{eq:bluefail} by at least~$2\delta\theta m$. Thus Markov's inequality at~$\delta\theta m$ and the deviation bound give, on~$E_Q$,
\begin{equation}\label{eq:columns}
 \Prob(V_Q\mid Y)\le P_\delta\Big(\sqrt t+\sum_z c_{Qz} e_z\Big),
 \qquad c_{Qz}=\frac1m\fe_Q h_z'\,.
\end{equation}
Set~$c_{Qz}=0$ off~$E_Q$ or for~$z\notin\F$.

\paragraph{The cost of missed occupations.}
Sum~\eqref{eq:columns} with weights~$w_{iQ}b_i$. The~$\sqrt t$ term gives the first term of~\eqref{eq:fresh} by~\eqref{eq:weights}. In Ising all slopes vanish. For hard-core put~$g_z=\sum_{i,Q}w_{iQ}b_i c_{Qz}$. To bound~$\sum_z g_z e_z$, first note that
\begin{equation*}
 \sum_z g_z p_z\le P_\delta\sum_i b_i,\qquad \max_z g_z\le P_\delta\,.
\end{equation*}
The first bound follows from~$\sum_z c_{Qz}p_z\le C$. For the second, each tested position puts weight at most~$C/\delta$ at any center by path reversal after~\eqref{eq:weights}, before multiplying by~$b_i\le C/d$. At most~$a d^R$ centers can use~$z$ at moderate degree, each with slope at most~$C d^{1-R}$. At high degree at most~$\Delta$ have nonzero slope. Summing over positions cancels~$1/m$.

Use stars for quantities conditional on arrivals so far. Each remaining site has reveal rate at most two. By~\eqref{eq:deficit}, the rate of missing an occupation at~$z$ is at most
\begin{equation*}
 2((1-\delta)p_z-q_z^*)_+\le 2|p_z^*-p_z|+2((1-\delta)p_z^*-q_z^*)_+\,.
\end{equation*}
The last terms sum to at most~$C\delta^{-3}D_*$ by~\eqref{eq:medium}, with~$\E[D_*\mid Y]\le D_Y$.

For the first terms put~$L_{iz}=|\Cov_{\pi^*}(X_i,X_z)|/\Var_{\pi^*}X_i$ on currently free sites and zero otherwise. A reveal at~$i$ changes~$p_z^*$ by~$L_{iz}|X_i-p_i^*|$ in absolute value, by binary regression. Its last factor has conditional mean at most~$p_i^*+q_i^*$ under the input. Thus the expected rate of increase of~$\sum_z g_z|p_z^*-p_z|$ given the past is at most
\begin{equation*}
 2\sum_{i,z} g_z L_{iz}(p_i^*+q_i^*)
 \le \frac Cr\left(\sum_z g_z p_z+\norm g_\infty D_*\right).
\end{equation*}
Indeed~$\sum_z L_{iz}\le C/r$ by Lemma~\ref{lem:crude}(i), so~\eqref{eq:huge} handles~$q_i^*>Bp_i^*$. For the rest, covariance symmetry and~\eqref{eq:free} give~$p_i^* L_{iz}\le C p_z L_{zi}$.

Integrating up to~$\theta$ and averaging the missed occupation rate over this interval gives
\begin{equation}\label{eq:price}
 \sum_z g_z e_z\le C\frac\theta r\sum_z g_zp_z+C\delta^{-3}\norm g_\infty D_Y
 \le P_\delta\Big(\sqrt t\sum_i b_i+D_Y\Big)\,,
\end{equation}
where we used~$\theta/r=\sqrt t/\delta$. Together~\eqref{eq:columns} and~\eqref{eq:price} prove~\eqref{eq:fresh}.

\par\bigskip
\phantomsection
\addcontentsline{toc}{section}{Lean verification}
\noindent\textbf{Lean verification.}
The \href{https://github.com/KeShih/critical-mixing}{Lean formalization} proves Theorems~\ref{thm:main} and~\ref{thm:entropy}. It gives witness graphs for all three lower bounds and allows site-dependent hard-core activities. The antiferromagnetic rate in Lean uses~$\log(e\rho)\asymp\log(1+\rho)$ for~$\rho\ge1$.

With \href{https://github.com/KeShih/critical-mixing/tree/main}{Lean and Mathlib~4.37.1}, we ran \mbox{\texttt{lake check -{}-paranoid}} in a Linux sandbox. All six checkers accepted the library. We also rebuilt it with \href{https://github.com/KeShih/critical-mixing/tree/lean-4.33.1}{Lean and Mathlib~4.33.1} and replayed it in a fresh kernel. Both builds use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

Lake Comparator matched fourteen statements from each build against separately compiled specifications, including bounds on total variation at integer times and the entropy inequality in terms of single-site conditional probabilities.
\clearpage
\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{.44em}
\bibitem{AJK}
Nima Anari, Vishesh Jain, Frederic Koehler, Huy Tuan Pham and Thuy-Duong Vuong.
\emph{Entropic independence II: Optimal sampling and concentration via restricted modified log-Sobolev inequalities}.
\href{https://arxiv.org/abs/2111.03247v1}{arXiv:2111.03247v1}, 2021.

\bibitem{ALO}
Nima Anari, Kuikui Liu and Shayan Oveis Gharan.
\emph{Spectral independence in high-dimensional expanders and applications to the hardcore model}.
\href{https://arxiv.org/abs/2001.00303v3}{arXiv:2001.00303v3}, 2020.

\bibitem{Bencs}
Ferenc Bencs, Leslie Ann Goldberg, Matthew Jenssen, Mark Jerrum, G\'abor Pete, Guus Regts and Yitong Yin.
\emph{On the self-intersection time of non-backtracking random walks}.
\href{https://arxiv.org/abs/2608.09729v1}{arXiv:2608.09729v1}, 2026.

\bibitem{CCYZ}
Xiaoyu Chen, Zongchen Chen, Yitong Yin and Xinyuan Zhang.
\emph{Rapid mixing at the uniqueness threshold}.
\href{https://arxiv.org/abs/2411.03413v3}{arXiv:2411.03413v3}, 2026.

\bibitem{CJMYZ}
Xiaoyu Chen, Zhe Ju, Tianshun Miao, Yitong Yin and Xinyuan Zhang.
\emph{Edge-tilting field dynamics: Rapid mixing at the uniqueness threshold and optimal mixing for Swendsen--Wang dynamics}.
\href{https://arxiv.org/abs/2604.10525v3}{arXiv:2604.10525v3}, 2026.

\bibitem{CE}
Yuansi Chen and Ronen Eldan.
\emph{Localization schemes: A framework for proving mixing bounds for Markov chains}.
\href{https://arxiv.org/abs/2203.04163v2}{arXiv:2203.04163v2}, 2022.

\bibitem{CJ}
Zongchen Chen and Tianhui Jiang.
\emph{Improved mixing of critical hardcore model}.
\href{https://arxiv.org/abs/2505.07515v2}{arXiv:2505.07515v2}, 2026.

\bibitem{Dozier}
Benjamin Dozier.
\emph{The birthday paradox for non-backtracking walks on regular graphs}.
\href{https://arxiv.org/abs/2608.26321v1}{arXiv:2608.26321v1}, 2026.

\bibitem{JLY}
Zhe Ju, Jingcheng Liu and Yitong Yin.
\emph{Fine-grained complexity across the computational phase transition}.
\href{https://arxiv.org/abs/2611.02702v1}{arXiv:2611.02702v1}, 2026.

\bibitem{LLY}
Liang Li, Pinyan Lu and Yitong Yin.
\href{https://doi.org/10.1137/1.9781611973105.5}{Correlation decay up to uniqueness in spin systems}.
In \emph{SODA}, pp.~67--84, 2013.
We cite \href{https://arxiv.org/abs/1111.7064v3}{arXiv:1111.7064v3}.

\bibitem{Pei}
Yan Ru Pei.
\emph{Critical and near-critical influence bounds for ferromagnetic Ising models}.
\href{https://arxiv.org/abs/2609.20866v1}{arXiv:2609.20866v1}, 2026.

\bibitem{PS24}
Kyprianos-Iason Prodromidis and Allan Sly.
\emph{Polynomial mixing of the critical Glauber dynamics for the Ising model}.
\href{https://arxiv.org/abs/2411.10318v1}{arXiv:2411.10318v1}, 2024.

\bibitem{PS26}
Kyprianos-Iason Prodromidis and Allan Sly.
\emph{Distribution of the magnetization of the critical Ising model on sparse random graphs}.
\href{https://arxiv.org/abs/2603.28702v1}{arXiv:2603.28702v1}, 2026.

\bibitem{SSSY}
Alistair Sinclair, Piyush Srivastava, Daniel \v{S}tefankovi\v{c} and Yitong Yin.
\href{https://doi.org/10.1007/s00440-016-0708-2}{Spatial mixing and the connective constant: Optimal bounds}.
\emph{Probability Theory and Related Fields} 168, 153--197, 2017.
We cite \href{https://arxiv.org/abs/1410.2595v1}{arXiv:1410.2595v1}.

\bibitem{W}
Dror Weitz.
\href{https://doi.org/10.1145/1132516.1132538}{Counting independent sets up to the tree threshold}.
In \emph{STOC}, pp.~140--149, 2006.
Numbering follows the \href{https://www.math.cmu.edu/~af1p/Teaching/Markov_Chain_Mixing/Papers/ind_from_tree.pdf}{full version}.

\end{thebibliography}
\end{document}